\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,array}
\usepackage{xcolor}
\definecolor{links}{RGB}{24,61,106}
\usepackage[colorlinks=true,linkcolor=links,citecolor=links,urlcolor=links]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\coNP}{\mathsf{coNP}}
\newcommand{\PH}{\mathsf{PH}}
\newcommand{\poly}{\mathrm{poly}}
\newcommand{\Pp}{\mathsf{P}/\poly}

\newcommand{\Sol}{\operatorname{Sol}}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\bits}{\{0,1\}}
\newcommand{\No}{\mathcal N}
\newcommand{\Yes}{\mathcal Y}
\newcommand{\UNSAT}{\mathsf{UNSAT}}

\newcommand{\good}{\mathcal G}
\newcommand{\dense}{\mathcal P}
\newcommand{\adv}{\varepsilon}
\newcommand{\UP}{\mathsf{UP}}
\newcommand{\coUP}{\mathsf{coUP}}
\newcommand{\Pclass}{\mathsf P}
\newcommand{\Prb}{\mathbb P}
\newcommand{\Lop}{\operatorname L}
\newcommand{\tower}{\operatorname E}
\newcommand{\crit}{\mathcal D}
\newcommand{\iter}[2]{#1^{\circ #2}}
\newif\ifanonymous
\anonymousfalse
\hypersetup{pdftitle={Polynomially Better Isolation Collapses the Polynomial Hierarchy},pdfauthor={Sebastian Ben Daniel}}
\title{\textbf{Polynomially Better Isolation Collapses\\the Polynomial Hierarchy}}
\ifanonymous
\author{}
\else
\author{Sebastian Ben Daniel\\Ben-Gurion University of the Negev}
\fi
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Two classical procedures thin out the satisfying assignments of an
$n$-variable circuit without finding any of them. Valiant and Vazirani
leave exactly one with probability $\Omega(1/n)$; Gupta leaves an odd
number with probability $1/2$. Dell, Kabanets, van Melkebeek and
Watanabe showed that success above $2/3$ by an inverse polynomial has
unlikely consequences for either goal, and left the range below open.
We show that neither probability can be improved by a polynomial
factor without collapsing the polynomial hierarchy, even by procedures
that read the circuit and return an arbitrary subpredicate.

For unique isolation, success $n^{-1+\eta}$ for any fixed $\eta>0$,
even only on circuits whose satisfying assignments form a nonempty
affine subspace, implies $\coNP\subseteq\NP/\poly$ and
$\PH=\mathsf S_2^{\NP}$. For odd isolation, success $1/2+n^{-c}$ for
any fixed $c>0$, even only on circuits with exactly two satisfying
assignments, implies $\NP\subseteq\Pp$. Both transfers are
quantitative. Unique success $\omega((\log n)/n)$ already gives
nondeterministic circuits of size $2^{o(v)}$ for unsatisfiability of
3-CNF formulas on $v$ variables, and odd success $1/2+2^{-o(n)}$ on all
satisfiable circuits contradicts a nonuniform exponential time
hypothesis. Both proofs pass a hidden pool of hard instances through a
chain of hybrids. The unique-isolation argument can only certify that
some retained point lies on a given side of a split, which is why its
conclusion is nondeterministic.

For both goals we determine exactly which success functions force these
conclusions relative to every oracle. In each case the condition asks
for a good arity in every polynomial window $[u,u^K]$: gain
$np(n)>u$ for unique isolation, excess at least $n^{-c}$ for odd
isolation. When the condition fails, an oracle supports pruning at the
given rate while its polynomial hierarchy is infinite, respectively
while $\UP\not\subseteq\Pp$. A second criterion, by iterating the
reciprocal success, characterizes when unique isolation gives
$\NP\subseteq\Pp$.
\end{abstract}

\section{Introduction}\label{sec:intro}

A circuit can have exponentially many satisfying assignments. Can one
delete all but one without first finding any of them? In the isolation
lemma of Valiant and Vazirani~\cite{VV}, a random system of affine
equations leaves exactly one satisfying assignment with probability
$\Omega(1/n)$. The loss comes from choosing a scale: an affine hash
tuned for two solutions is usually much too weak for a million. The
parity step of Toda's theorem asks for less, an odd number of
survivors, and Gupta~\cite{Gupta} attains this with probability $1/2$.
Here the loss is that a restriction chosen without looking at the
input cannot bias the parity of a set it never sees.
Dell, Kabanets, van Melkebeek and Watanabe~\cite{DKMW} asked whether
these probabilities can be improved. They showed that the order $1/n$
is optimal if the restriction is chosen independently of the input,
and that success above $2/3$ by an inverse polynomial has unlikely
consequences for both goals. A procedure that reads the circuit has
another option: it can try to infer the right scale, or avoid hashing
altogether.

We study what such a procedure would imply. For unique isolation we
even promise that the solution set is affine over $\F_2$. The input is
still an arbitrary Boolean circuit: no linear equations, dimension, or
basis are supplied. Given a basis and an offset, one could simply
retain the offset. Our implications use only products of singletons
and pairs represented by circuits. For odd isolation the promise is
stronger still: we use only inputs with exactly two solutions, which
are affine lines.

\subsection{Pruners}

A \emph{pruner} takes an $n$-variable circuit $H$ and a random tape $\rho$ and returns a circuit
$D$ on the same $n$ bits, with $\Sol(D)\subseteq\Sol(H)$ on every tape.
Here $\Sol(H)=\{x:H(x)=1\}$. The transformation may be nonuniform.
Its size, random tape length and output length are polynomial in the
description length of $H$. It has \emph{affine success $p$} if for all
sufficiently large $n$ and every circuit of any length whose solution
set is a nonempty affine subspace of $\F_2^n$,
\[
                  \Pr_\rho[|\Sol(D)|=1]\ge p(n).
\]
On failed tapes the output may have no solution. In a more permissive
\emph{projected} model the output is a circuit $D(x,w)$ with polynomially
many auxiliary bits, and $\Sol(D)=\{x:\exists w\ D(x,w)=1\}$.
We count retained points, not proofs. We call outputs without these
auxiliary bits \emph{ordinary}. Throughout, $\log$ is base two.

A pruner has \emph{odd success $p$} on a class of inputs if every
input $H$ in the class with $n$ variables satisfies
\[
                  \Pr_\rho[\,|\Sol(D)|\text{ is odd}\,]\ge p(n).
\]
Unless stated otherwise, odd success is required on all satisfiable
inputs and outputs are ordinary.

\subsection{Main results}

\begin{theorem}[Polynomial improvement of unique isolation]\label{thm:power}
For any constants $c>0$ and $0<\eta<1$, affine success
$p(n)\ge c n^{-1+\eta}$, even with projected outputs, implies
\[
             \coNP\subseteq\NP/\poly
             \quad\text{and hence}\quad
             \PH=\mathsf S_2^{\NP}.
\]
The same conclusion holds with $c L^{-1+\eta}$ in place of
$c n^{-1+\eta}$, where $L$ is the binary gate-list description length.
\end{theorem}

The inclusion says that unsatisfiability has polynomial-size
certificates checked using a polynomial amount of advice depending
only on input length. Its complement is $\NP\subseteq\coNP/\poly$.
The sharper hierarchy consequence uses the competing-provers method of
Cai, Chakaravarthy, Hemaspaandra and Ogihara~\cite{CCHO}. We include
the short argument for this collapse, which holds relative to every
oracle.

\begin{theorem}[Polynomial improvement of odd isolation]\label{thm:parity-main}
Fix $c>0$. A pruner with odd success $1/2+n^{-c}$ on every circuit
with exactly two satisfying assignments implies $\NP\subseteq\Pp$, and
hence $\PH=\Sigma_2^{\mathsf P}$. Conversely, $\NP\subseteq\Pp$ gives
a pruner with odd success one on all satisfiable circuits. Both
directions hold relative to every oracle; the converse pruner is
nonuniform.
\end{theorem}

This is Theorem~\ref{thm:sharp} together with the Karp--Lipton
theorem. The two theorems put the classical constructions at the two
ends of a polynomial scale. Valiant--Vazirani attains $\Omega(1/n)$,
and $n^{-1+\eta}$ already collapses the hierarchy. Gupta's
construction attains $1/2$, a small modification attains
$1/2+2^{-n-2}$ (Proposition~\ref{prop:baseline}), and $1/2+n^{-c}$
already puts $\NP$ in $\Pp$. In both cases the hypothesis is needed
only on very structured inputs. The conclusions differ because the
tests available in the two proofs differ (Section~\ref{sec:overview}).

Several refinements complement these theorems. First, for projected
outputs Theorem~\ref{thm:power} is an equivalence, which gives an
amplification statement: projected affine pruning with success
$n^{-1+\eta}$ yields nonuniform projected pruning with success one on
all satisfiable inputs (Corollary~\ref{cor:projected}). Second, the
collapse for unique isolation also holds for 3-CNF inputs, with $n$
counting all variables of the formula (Corollary~\ref{cor:cnf}).
Third, both transfers are quantitative at every rate. Success
$\omega((\log n)/n)$ on affine inputs gives nondeterministic circuits
of size $2^{o(v)}$ for unsatisfiability of 3-CNF formulas on $v$
variables (Corollary~\ref{cor:neth}). Odd success $1/2+\gamma$ on
two-solution inputs gives satisfiability circuits of size
$(s+\gamma^{-1})^{O(1)}$ (Corollary~\ref{cor:ladder}), and under a
nonuniform exponential time hypothesis every polynomial-size pruner
has worst-case odd success below $1/2+2^{-\epsilon n}$ at infinitely
many arities (Theorem~\ref{thm:nueth-parity}). Under the
nondeterministic analogue of that hypothesis (compare~\cite{CGIMPS}),
every polynomial-size pruner has affine success $O((\log n)/n)$ at
infinitely many arities. Assuming also indistinguishability
obfuscation, an earlier paper~\cite{BDobf} removes this logarithmic
factor.

\subsection{Exact relativized criteria}

By a relativizing implication we mean that the implication holds for
every Boolean oracle $A$. The input, transformation, output, advice
circuits and complexity classes all have access to this \emph{same}
oracle. Positive results therefore also hold in the ordinary model.
A counterexample oracle rules out such a universal implication; it
does not refute the corresponding unrelativized implication.

\begin{definition}[Conditions on success]\label{def:conditions}
For any $p:\mathbb N_{\ge1}\to[0,1]$, let $\good(p)$ denote
\begin{equation}\label{eq:window}
  \exists K\ge1\quad\forall u\text{ sufficiently large}\quad
  \exists n\in[u,u^K]\qquad np(n)>u .
\end{equation}
For positive $p$ with $f=\lceil1/p\rceil=n^{o(1)}$, fix a budget $x^C$
and define its suffix minimum
\[
           F_{x,C}(y)=\min_{y\le n\le x^C} f(n)
                      \qquad (1\le y\le x^C).
\]
Let $\crit(p)$ denote
\begin{equation}\label{eq:iter}
  \exists C,J\ge1\quad\forall x\text{ sufficiently large}\qquad
                   F_{x,C}^{\circ J}(x)\le\log x .
\end{equation}
All indices and parameters here are integers. The upper budget $x^C$
is held fixed throughout an iteration. For sufficiently large $x$ the
map takes values in its domain since $f(x^C)\le x^C$.
For odd isolation, let $\gamma:\mathbb N_{\ge1}\to[0,1/2]$ be an
arbitrary excess function and let $\dense(\gamma)$ denote
\begin{equation}\label{eq:dense-intro}
  \exists c,K\ge1\quad\forall v\text{ sufficiently large}\quad
  \exists n\in[v,v^K]\qquad \gamma(n)\ge n^{-c} .
\end{equation}
This is condition~\eqref{eq:irregular-density} of
Section~\ref{sec:oracle-barrier}.
\end{definition}

\begin{theorem}[Unique isolation: two relativizing criteria]\label{thm:main}
The following statements require no computability assumption on $p$.
\begin{enumerate}
\item\label{item:window}
If $\good(p)$ holds, then for every oracle $A$, affine success $p$
even with projected outputs implies
$\coNP^A\subseteq\NP^A/\poly$ and $\PH^A=\mathsf S_2^{\NP^A}=\Sigma_3^{\mathsf P,A}$.
If $\good(p)$ fails, there exists an oracle $A$ with
$\coUP^A\not\subseteq\NP^A/\poly$ and infinite $\PH^A$, supporting
uniform pruning with success $p$ on all satisfiable inputs.
\item\label{item:iterate}
Suppose $f=\lceil1/p\rceil=n^{o(1)}$. If $\crit(p)$ holds, then
for every oracle $O$, affine success $p$ with ordinary outputs implies
$\NP^O\subseteq\Pclass^O/\poly$.
If $\crit(p)$ fails, some oracle $O$ supports uniform pruning with
success $p$ on all satisfiable inputs while
$(\UP\cap\coUP)^O\not\subseteq\Pclass^O/\poly$.
\end{enumerate}
Both counterexamples use ordinary outputs and work uniformly over
description length. Here $\UP$ uses at most one accepting computation
on every input, and $\coUP$ is its complement class.
\end{theorem}

\begin{theorem}[Odd isolation: an exact relativizing criterion]\label{thm:parity-dichotomy}
Let $\gamma:\mathbb N_{\ge1}\to[0,1/2]$ be arbitrary. If
$\dense(\gamma)$ holds, then for every oracle $A$, odd success
$1/2+\gamma(n)$ on every satisfiable circuit implies
$\NP^A\subseteq\Pclass^A/\poly$. If $\dense(\gamma)$ fails, there is an
oracle $A$ supporting a uniform polynomial-time pruner with odd success
$1/2+\gamma(n)$ on every satisfiable oracle circuit, while
$\UP^A\not\subseteq\Pclass^A/\poly$.
\end{theorem}

This is Theorem~\ref{thm:irregular-dichotomy}. The window conditions
$\good(p)$ and $\dense(\gamma)$ have the same shape. Both ask for a
good arity in every polynomial window; good means gain $np(n)>u$ for
unique isolation and excess at least $n^{-c}$ for odd isolation. A rate
that is good only on sparse windows is defeated by an oracle in both
cases. Polynomial improvement over the classical constructions is
therefore exactly the reach of relativizing arguments, for both goals.

The first criterion distinguishes success $n^{-0.99}$ from
$(\log n)/n$. More generally, $p(n)\ge c n^{-1+\eta}$ satisfies
\eqref{eq:window} with any $K>1/\eta$, whereas $np(n)=n^{o(1)}$
fails it: on $[u,u^K]$ the gain is eventually at most $u^{1/2}$.
For nondecreasing $f$, the minimum in~\eqref{eq:iter} is simply
$f(y)$, giving Theorem~\ref{thm:mono}. The two criteria have different
domains: we do not assert a deterministic classification for arbitrary
$p$. Nevertheless, the single example $1/f_-$ gives a counterexample
oracle for \emph{every} fixed success $n^{-\delta}$, $\delta>0$,
as far as the deterministic conclusion is concerned. In that same
world the hierarchy collapses by part~\ref{item:window}.

What if the goal is to decide satisfiability by \emph{deterministic}
polynomial-size circuits? Earlier work~\cite{BD} obtains this conclusion
at inverse-polylogarithmic success and, more generally, at
$2^{-C(\log\log n)^a}$ for any fixed $a,C>0$. The next result identifies
the relevant operation on the reciprocal success: composition.

\begin{theorem}[Iteration, monotone case]\label{thm:mono}
Let $0<p(n)\le1$ and suppose $f(n)=\lceil 1/p(n)\rceil$ is
nondecreasing and $n^{o(1)}$. Consider the condition
\begin{equation}\label{eq:mono}
       \exists J\ge1\quad\forall n\text{ sufficiently large},\qquad
                 \iter{f}{J}(n)\le\log n .
\end{equation}
Here $\iter{f}{J}$ means $J$ successive applications of $f$.
If~\eqref{eq:mono} holds, affine success $p$ with ordinary outputs
implies $\NP\subseteq\Pp$, relative to every oracle.
If it fails, there is an oracle $O$ supporting a uniform pruner with
success $p$ on every satisfiable oracle circuit, yet
$(\UP\cap\coUP)^O\not\subseteq\Pclass^O/\poly$.
\end{theorem}

For an example beyond the displayed range of~\cite{BD}, set
$z=\log\log n$ and, for large $n$, take
\[
  f_+(n)=\left\lceil 2^{\,2^{(\log z)^2}}\right\rceil,\qquad
  f_-(n)=\left\lceil 2^{\,2^{\sqrt z}}\right\rceil .
\]
Both functions grow subpolynomially. To compare them, note that
\[
 \log\log f_+^{\circ 2}(n)=O((\log\log z)^2)
          =o(\log z),\qquad \log\log(\log n)=\log z.
\]
 Thus $J=2$ suffices, even though
$\log f_+(n)$ dominates every fixed power of $z$.
For $f_-$, the same two logarithms after $J$ iterations give at least
$z^{1/2^J}$, exceeding $\log z$ for every fixed $J$ eventually.
Thus $1/f_-$ is already on the other side of the deterministic
criterion, although it easily suffices for Theorem~\ref{thm:power}.

\subsection{Why the thresholds differ}

The table summarizes the consequences for ordinary outputs. An oracle
entry gives a counterexample to a relativizing implication at that
rate.
\begin{center}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}llll@{}}
\toprule
Goal & Success & $\coNP\subseteq\NP/\poly$ & $\NP\subseteq\Pp$\\
\midrule
Unique & $1/f_+(n)$ & follows & follows\\
 & $1/f_-(n)$ & follows & oracle counterexample\\
 & $n^{-\delta}$, fixed $0<\delta<1$ & follows & oracle counterexample\\
 & $(\log n)/n$ & oracle counterexample & oracle counterexample\\
\midrule
Odd & $1/2+n^{-c}$ & follows & follows\\
 & $1/2+\gamma(n)$, $\gamma$ negligible & not determined & oracle counterexample\\
\bottomrule
\end{tabular}
\end{center}
Unconditionally, Valiant--Vazirani attains $\Omega(1/n)$ and
Proposition~\ref{prop:baseline} attains $1/2+2^{-n-2}$. Just above the
last unique row, every rate $\omega((\log n)/n)$ contradicts a
nonuniform form of the nondeterministic exponential time hypothesis
(Corollary~\ref{cor:neth}), also relative to every oracle.

\section{Technical overview}\label{sec:overview}

Both collapses begin with the same finite minimax dichotomy. Fix small
circuits on $v$ bits promised to have zero or one solution. Either a
small circuit separates the empty instances from the uniquely
satisfiable ones, which suffices by the Valiant--Vazirani reduction,
or there are two distributions $\mu_0$ on empty instances and $\mu_1$
on uniquely satisfiable ones that fool every small test. In the second
case we build a pool of independent instances, run the pruner on a
circuit assembled from the pool, and replace instances one at a time.
Each replacement is invisible to small tests, so a statistic of the
pruner's output barely moves. At the end of the chain all instances are
identically distributed, and symmetry bounds the statistic. The two
goals differ in which tests the hybrid may use.

\paragraph{Odd isolation: a two-sided test.}
A hidden pair $B$ of pool positions draws from $\mu_1$ and the rest from
$\mu_0$, so the pool has exactly two solutions. Let $Z$ be the parity of
the number of the two active witnesses that the output retains; then
$\E Z\ge1/2+\gamma-O(\epsilon)$. Now replace the inactive instances by
$\mu_1$ instances. For each replacement, $Z$ is computed by a small
\emph{deterministic} circuit of the varying instance: it hardwires the
other instances, the random tape, and the two active witnesses, none of
which depend on that instance. At the end all instances are identically
distributed and independent of $B$. Whatever set $T$ the pruner
retains, a random pair hits $T$ an odd number of times with probability
at most $1/2+O(1/M)$ for a pool of size $M$. With $M=\Theta(1/\gamma)$
this is a contradiction, and the separator alternative gives
$\NP\subseteq\Pp$.

\paragraph{Unique isolation: a one-sided test.}
The same idea fails for unique isolation. A useful statistic would have
to recognize that the output has exactly one point, and no small
deterministic test can do that. We use a test that only ever certifies
a hit. Build $t$ blocks, each consisting of two tagged slots, and
require a solution in the selected slot of every block. Initially one
random slot per block is occupied by a $\mu_1$ instance and the other
by a $\mu_0$ instance. Open the other slots one by one. Each change
doubles the solution set, preserving its affine structure. Just before
a change, asking whether any retained point uses the old tag is
equivalent to asking whether the output is nonempty. Just after the
change, the old tag is a fair coin independent of the circuit, so a
singleton misses the old tag half the time. The test is
nondeterministic: guess a retained point with the specified tag. So the
minimax step must fool nondeterministic tests, and its separator
alternative is a nondeterministic circuit for unsatisfiability. The
comparison is one-sided: replacing an empty instance by a uniquely
satisfiable one can hardly \emph{decrease} acceptance by any small
nondeterministic test, and we never need the reverse inequality, which
fails for the satisfiability test itself. If $q_j$ is the probability
of a nonempty output after $j$ changes, we obtain
\[
                    q_{j+1}\ \ge\ q_j+p(n)/2-\epsilon .
\]
For $\epsilon=o(p(n))$, a probability cannot grow this way for more
than about $2/p(n)$ steps. Section~\ref{sec:transfer} uses no
certificates of uniqueness and no assumption on the size of a failed
output.

\paragraph{Why a deterministic test costs more.}
Ben Daniel~\cite{BD} uses products and a minimax comparison to test
uniqueness in a hidden region by recursive SAT calls. At $n\approx tv$
one needs $tp(n)$ bounded away from zero, and a decreasing recursion
also needs $t<v$. For $p(n)=n^{-\delta}$ these demands conflict when
$\delta>1/2$. The certified test has no such second constraint. If
deterministic decisions are required, we can still implement that
same test by a \emph{single} SAT query: after fixing the other slots,
the old half is a known product, described by at most $t$ choice bits.
It is enough to reach logarithmic width in a constant number of steps.
Section~\ref{sec:iterate} shows why the polynomial overheads in the
width disappear from the criterion for subpolynomial $f$.

\paragraph{Two kinds of oracle help.}
The converse constructions must work even when the circuit being
pruned queries the pruning aids supplied by the oracle. In
Section~\ref{sec:oracle-window}, an oracle reduces a satisfying set
to a short list, recording only the row numbers of unexpected positive
queries to a hidden table. A verification procedure chooses one
representative per record without reading the whole table. This keeps
empty rows hard even for advised nondeterministic circuits. A depth
hierarchy argument then keeps the entire polynomial hierarchy infinite.
Section~\ref{sec:detoracle} instead gives a single hidden solution on
dense inputs. A deterministic circuit can probe this solution only
at individual addresses. Counting complete transcripts across all its
inputs bounds the information gained, including through nested queries.
The number of relevant nesting levels is constant for each polynomial
size bound. This is the source of the constant number of iterations
in~\eqref{eq:iter}.

\paragraph{An oracle for odd isolation.}
For every circuit description $H$ and seed $r$, the oracle of
Section~\ref{sec:oracle-barrier} has a row of $2^n$ answers at a much
longer query length. It is a uniform truth table, corrected at the
first solution of $H$ so that its parity on $\Sol(H)$ equals an
independent bit with bias about $2\gamma(n)$. The pruner outputs $H$
conjoined with a random row. The hard language asks whether a hidden
witness exists in a random base block and lies in $\UP^A$. In a
reference world every large row has a fair bit; there a small circuit
can be simulated with few base queries, and a counting lemma shows that
it cannot decide the language. The true and reference worlds differ
only in the biases of the large rows, which are at most
$m^{-\omega(1)}$. The event that some small circuit decides the
language unrolls into a circuit of constant depth with AND, OR and
parity gates over these coins. Its degree over $\F_2$ is too small to
distinguish coins of such small bias~\cite{LSSTV,SrinivasanHegedus}.
For an arbitrary $\gamma$ failing $\dense(\gamma)$, the same argument
runs along the infinitely many windows on which the excess is small.

\subsection{Related work}

Dell, Kabanets, van Melkebeek and Watanabe~\cite[Theorem~3.8]{DKMW}
obtain $\coNP\subseteq\NP/\poly$ from witness-recoverable
disambiguation above $2/3$ by an inverse polynomial on deterministic
inputs (part~(v)), or at inverse-polynomial success under a
satisfiability preservation requirement on nondeterministic inputs
(part~(iii)). Their success thresholds are constants or
satisfiability preservation is assumed; ours is $n^{-1+\eta}$ on
deterministic affine inputs, and the output may be empty on failed
tapes. For parity they prove the collapse above $2/3$ by an inverse
polynomial~\cite[Corollary~3.5]{DKMW} and leave $1/2<p\le2/3$ open;
Theorem~\ref{thm:parity-main} settles that range.
Ben Daniel~\cite{constant} treats constant success on affine inputs,
and~\cite{BD} obtains $\NP\subseteq\Pp$ from unique isolation at
inverse-polylogarithmic success. For outputs required to be explicit
affine restrictions, a polynomial improvement already gives
deterministic circuits~\cite{explicit}. Assuming indistinguishability
obfuscation secure against nonuniform adversaries,~\cite{BDobf} shows
that affine success $\omega(1/n)$ gives circuits of size $2^{o(v)}$
for 3-SAT; its Tseitin transfer is of the same kind as
Corollary~\ref{cor:cnf}. Here the word \emph{affine} constrains only
the input solution set. An ordinary output can compute an arbitrary
Boolean predicate.

Gupta~\cite{Gupta} isolates an odd number of elements with probability
$1/2$. Fried and Yaron~\cite{FY} study the algorithmic content of
Toda's theorem, including oblivious sieves. Beigel, Buhrman and
Fortnow~\cite{BBF} give an oracle with $\mathsf P=\mathord\oplus\mathsf P$
and $\NP=\mathsf{EXP}$; there randomized isolation already puts $\NP$ in
$\mathsf{BPP}$, so it gives no separation of the kind proved here.
Hemaspaandra, Ogihara and Wechsung~\cite{HOW02} and the survey of
Faliszewski and Hemaspaandra~\cite{FH06} study deterministic refinement
of $\NP$ solution sets to prescribed cardinalities. The oracle for odd
isolation uses coin-problem degree bounds of Limaye, Sreenivasaiah,
Srinivasan, Tripathi and Venkitesh~\cite{LSSTV} and of
Srinivasan~\cite{SrinivasanHegedus}, and the hierarchy oracle uses the
depth hierarchy theorem of Rossman, Servedio and Tan~\cite{RST}.

\paragraph{Organization.}
Section~\ref{sec:transfer} proves Theorem~\ref{thm:power} and its
quantitative forms. Section~\ref{sec:iterate} proves the positive half
of the iteration criterion. Section~\ref{sec:parity} proves
Theorem~\ref{thm:parity-main}, its quantitative forms, and the
conditional exponential bound. Sections~\ref{sec:oracle-window}
and~\ref{sec:detoracle} construct the oracles for unique isolation, and
Section~\ref{sec:oracle-barrier} constructs the oracle for odd
isolation.

\section{Unique isolation: a one-sided transfer}\label{sec:transfer}

Fix an oracle, suppressing it in notation. We use explicit gate lists
charging for declared inputs, guess bits and query wires. A description
of length $L$ has at most $L$ gates and no query longer than $L$.
Circuits are padded to fixed input lengths for simulation; constants
and advice are counted. For integers $s\ge v\ge1$,
consider deterministic circuit descriptions of length at most $s$ on
$v$ bits. Let $\No$ denote those having no solution, and $\Yes$ those
having exactly one. Pad descriptions to a common length $\ell=O(s)$
by an unambiguous encoding. An input with fewer variables can be
extended by constraining all extra variables to zero. A nondeterministic
test $T$ has Boolean value one if some proof makes it accept. Size
charges the proof length as well as all gates and wires.

\begin{lemma}[One-sided comparison]\label{lem:minimax}
Fix a size bound $S$ and $0<\adv<1$. At least one of the following holds:
\begin{enumerate}
\item There is a nondeterministic circuit of size
$\poly(S,\ell,1/\adv)$ accepting every member of $\No$ and rejecting
every member of $\Yes$.
\item There exist distributions $\mu_0$ on $\No$ and $\mu_1$ on $\Yes$
such that for every nondeterministic test of size at most $S$,
\begin{equation}\label{eq:one}
          \E_{\mu_0}T \ \le\ \E_{\mu_1}T+\adv .
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
Empty promise classes are trivial. Consider the finite zero-sum game
with a maximizing test $T$ and a minimizing pair $(N,Y)$, with payoff
$T(N)-T(Y)$. If the value is at most $\adv$, the two marginals of a
minimizing strategy give~\eqref{eq:one}. Otherwise a mixture of tests
has acceptance probabilities separated by more than $\adv$ for
\emph{every} such pair. Sample $O((\ell+1)/\adv^2)$ tests independently
from it. By Hoeffding's inequality and a union bound there is a fixed
list whose empirical probabilities are within $\adv/4$ of the mixture
on every input. Some integer threshold on the number of accepting tests
therefore separates the classes. Guess that many distinct list indices
and accepting proofs for them, verifying all claims. This threshold
uses no certificates of rejection. In particular we never complement
a nondeterministic test.

The same dichotomy holds with deterministic tests and a deterministic
separator: evaluate all sampled tests and count the accepting ones.
In that case the separator size is at most
$\poly(\ell,1/\adv)(S+1)$, by using disjoint copies of the tests.
\end{proof}

\begin{theorem}[Finite transfer]\label{thm:finite}
Let $t\ge1$ and $n\ge t(v+1)$. Suppose the pruner guarantees
success $p(n)$ at this arity and
\[
                \Delta=p(n)-\frac{2}{t+2}>0 .
\]
Then $\UNSAT$ on descriptions of length at most $s$ with at most $v$
variables has nondeterministic circuits of size
$\poly(s+n+\Delta^{-1})$. The polynomial depends only on the pruner
and the encoding. Only products of tagged singletons and pairs,
with coordinates fixed to zero for padding, require the guarantee.
\end{theorem}

\begin{proof}
We first separate $\No$ from $\Yes$. Set $\adv=\Delta/4$ in
Lemma~\ref{lem:minimax}, with $S=\poly(s+n)$ large enough for the
test below. Suppose the distributions in its second alternative exist.

\paragraph{The parents.}
In experiment $j=0,\ldots,t$ independently fill $t$ blocks. In a
block $i\le j$, both slots $E_{i,0},E_{i,1}$ are independent draws
from $\mu_1$. For $i>j$, choose a fair bit $c_i$, put an independent
draw from $\mu_1$ in slot $c_i$ and one from $\mu_0$ in the other.
On tag bits $b_i$, strings $x_i\in\bits^v$, and padding $z$ of length
$n-t(v+1)$, form the circuit
\[
       H_j(b,x,z)=[z=0]\ \wedge\
                       \bigwedge_{i=1}^t E_{i,b_i}(x_i).
\]
Use a fixed layout that reveals no stage or preferred tag other than
the contents of the slots. For example, use a universal evaluation
circuit with each padded description written as constants. The tags
ensure two distinct points even if the two unique witnesses coincide.
Each block is a singleton or a pair, hence affine over $\F_2$. The
whole set is nonempty affine with $2^j$ points. Write $D_j$ for the
random output and put
\[
 q_j=\Pr[\Sol(D_j)\ne\varnothing],\qquad
 a_j=\Pr[|\Sol(D_j)|=1]\ge p(n).
\]

\paragraph{One change of slot.}
At stage $j<t$, write $i=j+1$ and $c=c_i$. Test the event
\begin{equation}\label{eq:hit}
        \text{some retained point has }b_i=c .
\end{equation}
With all slots other than $E_{i,1-c}$, the bit $c$, and the pruner
coins fixed, this is a nondeterministic test of the remaining
description. Build the parent, run the pruner, guess a full point
with the specified tag, and verify it on the output, also guessing
a projection proof if necessary. All hardwired data, description
processing, the pruner and universal evaluation fit in
$S=\poly(s+n)$. In the oracle model a universal circuit can evaluate
all possible query lengths up to the size bound and select the
specified answer. This incurs polynomial overhead.

Before the change, containment makes the probability of~\eqref{eq:hit}
exactly $q_j$. Replace the $\mu_0$ slot by a fresh $\mu_1$ slot.
By~\eqref{eq:one}, averaged over the fixed data, the new hit probability
is at least $q_j-\adv$. The new parent has law $H_{j+1}$, and $c$ is
a fair bit independent of the entire new description and output:
the two slots are now identically and independently distributed.
An empty output never hits, a singleton hits with probability $1/2$,
and any other output hits with probability at most one. Therefore
\begin{equation}\label{eq:telescope}
           q_j-\adv\ \le\ q_{j+1}-\tfrac12 a_{j+1}.
\end{equation}
This is the reason for choosing the orientation in~\eqref{eq:one}.
The proof requires no estimate at all on how many points survive
a failed isolation attempt.

\paragraph{Summing.}
Since $q_0\ge p(n)$ and $q_t\le1$, summing~\eqref{eq:telescope} yields
\[
       p(n)+\tfrac{t}{2}p(n)\le 1+t\adv,\qquad
       p(n)\le\frac{2}{t+2}+\frac{2t}{t+2}\adv .
\]
This contradicts the chosen gap. The first alternative of
Lemma~\ref{lem:minimax} gives the promised separator.

\paragraph{Removing the promise.}
Apply the promise argument above with a slot-length budget
$\ell'=\poly(s+v)$ large enough to include the following restrictions
and zero padding for shorter witnesses. This enlargement is made
before choosing the tests or their distributions. Choose $v+1$ independent random
affine equations and consider every nonempty prefix, without adding
variables. If the original set has $M>0$ points, some prefix length
$r$ makes $\lambda=M2^{-r}\in(1/4,1/2]$. The number $X$ left by that
prefix satisfies
\[
 \Pr[X=1]\ \ge\ \E X-\E[X(X-1)]
 \ \ge\ \lambda-\lambda^2\ \ge\ 3/16
\]
by pairwise independence. As in~\cite{VV}, every unsatisfiable input
remains so. A union bound over descriptions fixes $O(s+1)$ independent
row lists that hit every satisfiable input in at least one singleton
prefix. Require an accepting proof of the separator on \emph{every}
prefix of every list. On an unsatisfiable input all proofs exist.
On a satisfiable input at least one is impossible. The separator's
behavior on sets of size greater than one is irrelevant. The enlargement
and the conjunction have polynomial cost, as claimed.
\end{proof}

\begin{proof}[Positive direction of Theorem~\ref{thm:main}, part~\ref{item:window}]
For a large input budget take $v=s$ and $u=4(v+1)$. Hardwire a
choice of $n$ from~\eqref{eq:window} and take $t=\lfloor n/(v+1)\rfloor$.
Then
\[
           p(n)-2/(t+2)>2(v+1)/n .
\]
Both $n$ and the inverse gap are polynomial in $s$. Theorem~\ref{thm:finite}
gives $\coNP^A\subseteq\NP^A/\poly$ by completeness of oracle
circuit unsatisfiability. Complementing the inclusion gives
$\NP^A\subseteq\coNP^A/\poly$.

The basic collapse relativizes. For a $\Pi_3^{\mathsf P,A}$ predicate $\forall a\,\exists b\,\forall c\,
R^A(x,a,b,c)$, guess a polynomial-size verifier $V$ for the inner
universal statement, using the inclusion just proved. Require
\[
 \begin{split}
 &\forall a,b,z,c\quad (V^A(x,a,b,z)=1\ \Longrightarrow\ R^A(x,a,b,c)),\\
 &\forall a\quad\exists b,z\quad V^A(x,a,b,z)=1 .
 \end{split}
\]
The conjunction is $\Pi_2^{\mathsf P,A}$ after guessing $V$; the
soundness check prevents a false positive. A correct verifier exists
on yes inputs. Thus $\Pi_3^{\mathsf P,A}\subseteq\Sigma_3^{\mathsf P,A}$,
giving the collapse.

For completeness, the same verification gives the sharper symmetric
collapse, following the competing-provers method of Cai, Chakaravarthy,
Hemaspaandra and Ogihara~\cite{CCHO}.
In $\mathsf S_2^{\NP^A}$ two players simultaneously send polynomially
long messages to a deterministic polynomial-time referee with an
$\NP^A$ oracle. On a yes input the first player has a message forcing
acceptance against every reply; on a no input the second has a message
forcing rejection against every first message. Here the first message
is $V$ and the second is $a$. Reject malformed verifiers and use fixed
lengths for challenges. With one $\NP^A$ query the referee checks for
a counterexample to the first line above, over \emph{all} $a,b,z,c$.
It rejects if one exists. Otherwise it accepts precisely if a second
query finds $b,z$ satisfying $V^A(x,a,b,z)=1$ for the supplied $a$.
On yes inputs a correct $V$ wins. On no inputs there is a single $a$
such that every $b$ has a refuting $c$; this $a$ defeats every sound
$V$, and unsound verifiers lose the first check. Thus
$\Pi_3^{\mathsf P,A}\subseteq\mathsf S_2^{\NP^A}$. Conversely the
existential--universal description of a winning first message puts
the symmetric class in $\PH^A$. Together with the collapse just proved
this gives $\PH^A=\mathsf S_2^{\NP^A}$.
\end{proof}

\begin{corollary}[Projected output]\label{cor:projected}
When $\good(p)$ holds, nonuniform projected affine pruning with success
$p$ is equivalent to $\coNP\subseteq\NP/\poly$, also relative to every
oracle. Under the inclusion one can achieve success one on all
satisfiable inputs in this model.
\end{corollary}
\begin{proof}
For the reverse direction, retain $x$ if $H(x)=1$ and there is no
lexicographically earlier satisfying point. The second condition on
$(H,x)$ is in $\coNP$ and therefore has an advised existential verifier.
Different proofs count as the same retained point. This step does not
give ordinary circuit output.
\end{proof}

\begin{corollary}[Witness-recoverable disambiguation]\label{cor:recovery}
The finite transfer and Theorem~\ref{thm:main}, part 1, also apply
to the witness-recoverable model of~\cite[Section 2.2]{DKMW} on
affine inputs. The output $J$ may have a different set of variables.
With probability at least $p(n)$ it must have a unique satisfying
assignment $y$ and a polynomial-time recovery map $W$ must return a
satisfying assignment $W(H,J,y)$ of $H$ on that same event.
There is no requirement on the recovered strings on other tapes.
\end{corollary}
\begin{proof}
Use the standard projection from~\cite{DKMW}: retain $x$ if
$H(x)=1$ and there exists $y$ with $J(y)=1$ and $W(H,J,y)=x$.
This enforces containment on every tape and retains precisely one
point on a successful tape. Guess extra proof bits if $J$ itself
has projected output. No hypothesis about $W$ on failed tapes is
used. More generally, only uniqueness of the \emph{valid recovered
point} on successful tapes is needed.
\end{proof}

\subsection{Quantitative consequences and variants}

\paragraph{Powers and slower improvements.}
At success $c n^{-\delta}$ for $0<\delta<1$, take
$t=\lceil C(v+1)^{\delta/(1-\delta)}\rceil$ and $n=t(v+1)$.
For $cC^{1-\delta}\ge4$ we have $t p(n)\ge4$ and the gap is at least
$2/t$. The arity is $O_{c,\delta}((v+1)^{1/(1-\delta)})$.
For example $\delta=3/4$ uses order $v^3$ blocks and order $v^4$
variables. The proof pays a polynomial in this larger number.
In general, any $n$ with $np(n)\ge4(v+1)$ gives nondeterministic
$\UNSAT$ circuits of size $\poly(s+n)$ by the same calculation.
For $p(n)\ge(\log n)^{1+\eta}/n$ with $\eta>0$, this gives
$\poly(s)2^{O(v^{1/(1+\eta)})}$ size by taking
$n=\lceil 2^{(4(v+1))^{1/(1+\eta)}}\rceil$.
This last conclusion is a size tradeoff, not a polynomial hierarchy
collapse. The tradeoff becomes meaningful as soon as the improvement
over $1/n$ exceeds a logarithmic factor.

\begin{corollary}[Logarithmic improvements]\label{cor:neth}
Suppose a pruner has affine success $p$, even with projected outputs,
where $np(n)/\log n\to\infty$. There is a constant $C$ such that for
every $\epsilon>0$ and all sufficiently large $v$, unsatisfiability of
circuits with at most $v$ variables and description length at most $s$
has nondeterministic circuits of size $(s+2^{\epsilon v})^{C}$.
In particular, unsatisfiability of 3-CNF formulas on $v$ variables has
nondeterministic circuits of size $2^{o(v)}$.
\end{corollary}
\begin{proof}
Fix $\epsilon$, let $n=\lceil2^{\epsilon v}\rceil$ and
$t=\lfloor n/(v+1)\rfloor$. For large $v$ we have
$np(n)\ge(8/\epsilon)\log n\ge 8v\ge4(v+1)$. Since $t+2>n/(v+1)$,
\[
      p(n)-\frac2{t+2}>\frac{4(v+1)}n-\frac{2(v+1)}n=\frac{2(v+1)}n .
\]
Theorem~\ref{thm:finite} gives size $\poly(s+n)$ with a polynomial
independent of $\epsilon$. A 3-CNF formula on $v$ variables without
repeated clauses has description length $O(v^3\log v)$.
\end{proof}

The last conclusion contradicts a nonuniform form of the
nondeterministic exponential time hypothesis: for some $\delta>0$ and
infinitely many $v$, unsatisfiability of 3-CNF formulas on $v$
variables has no nondeterministic circuits of size $2^{\delta v}$.
Compare NETH, NSETH and the nonuniform form of the latter
in~\cite{CGIMPS}. The proof of Theorem~\ref{thm:finite} relativizes,
and so does the corollary. Under this hypothesis every polynomial-size
pruner has affine success $O((\log n)/n)$ at infinitely many arities. So the Valiant--Vazirani
bound can be improved by at most a logarithmic factor, even on affine
inputs and by procedures that read the circuit. No cryptographic
assumption is used. Assuming indistinguishability obfuscation secure
against nonuniform adversaries,~\cite{BDobf} removes the logarithmic
factor under the deterministic form of the hypothesis.

\begin{corollary}[Description length]\label{cor:length}
In an ordinary binary gate-list encoding, if affine pruning succeeds
with probability at least $c L^{-1+\eta}$ on every sufficiently long
promised description of length $L$, for fixed $c>0$ and
$0<\eta<1$, then $\coNP\subseteq\NP/\poly$. In particular this
covers $c/(\log L)^2$.
\end{corollary}
\begin{proof}
Work at original description budget $s$, with $v\le s$, including
a polynomial enlargement for the hash prefixes in the proof of
Theorem~\ref{thm:finite}. A fixed universal evaluator for one padded
slot costs $\poly(s)$ gates and wires. Use $2t$ copies, multiplex their
answers by the corresponding tags, and take the conjunction. Encoding
each wire address in $O(\log(t+s))$ bits gives, for some fixed $a,C$,
\[
       t\le L\le C t s^a\log(t+s)
\]
on every parent; there is no universal simulation of the \emph{entire}
parent in this description. For $t=\lceil s^D\rceil$ and
$D\eta>a(1-\eta)$, the common lower bound
$p_*=c(Cts^a\log(t+s))^{-1+\eta}$ satisfies $tp_*\to\infty$.
The proof of Theorem~\ref{thm:finite} uses only this common lower bound
on the parents. All tests are polynomial in $s$, and the gap exceeds
$1/t$ for large $s$. Together with~\eqref{eq:window}, this proves both
assertions of Theorem~\ref{thm:power}.
\end{proof}

\begin{corollary}[3-CNF inputs]\label{cor:cnf}
Fix $c>0$ and $0<\eta<1$. Suppose a polynomial-size randomized
transformation maps every 3-CNF formula $\varphi$ on $N$ variables $y$
to a circuit $\psi(y,w)$ with polynomially many auxiliary bits, such
that every $y$ with $\exists w\ \psi(y,w)=1$ satisfies $\varphi$, and
such that exactly one such $y$ exists with probability at least
$cN^{-1+\eta}$ whenever $\varphi$ is satisfiable. Then
$\coNP\subseteq\NP/\poly$. Here $N$ counts all variables of the
formula.
\end{corollary}
\begin{proof}
In the proof of Corollary~\ref{cor:length} every parent may be taken
to be a circuit of fan-in two with $O(ts^a)$ inputs and gates, after
increasing $a$.
Introduce one variable per gate, with the usual clauses of width at
most three stating that each gate variable equals the value of its
gate and that the output is one. The resulting formula has
$N=O(ts^a)$ variables. Its satisfying assignments are the pairs
$(x,g(x))$ with $x$ a solution of the parent, where $g(x)$ lists the
gate values. Apply the transformation and read $\psi((x,g),w)$ as a
projected output on $x$ with auxiliary bits $(g,w)$. Containment
holds, and the number of retained $x$ equals the number of retained
pairs because $g$ is determined by $x$. This is a projected pruner
with success $\Omega((ts^a)^{-1+\eta})$ on every parent, which is all
that the proof of Corollary~\ref{cor:length} uses.
\end{proof}

\begin{proposition}[Bounded ambiguity]\label{prop:list}
Suppose success means retaining between one and $B$ distinct points,
where $B\ge1$. Let $1\le r\le t$, $B<2^r$, and
$h=\lfloor t/r\rfloor$. In Theorem~\ref{thm:finite} one may replace
$2/(t+2)$ by
\[
               \frac{1}{1+h(1-B2^{-r})}.
\]
The size remains polynomial in $s+n$ and the inverse of the new gap.
\end{proposition}
\begin{proof}
Jump from stage $j$ to $j+r$ for $j=0,r,\ldots,(h-1)r$.
Test whether a surviving point agrees with all $r$ old tags in the
changed blocks. Replace the $r$ slots one at a time, retaining the
same test;~\eqref{eq:one} loses at most $r\adv$ in total. At the end
the old tag vector is uniform and independent of the output. On success
there are at most $B$ tag patterns, giving
\[
 q_j-r\adv\le q_{j+r}-(1-B2^{-r})p(n).
\]
Summation gives $[1+h(1-B2^{-r})]p(n)\le1+hr\adv$. For positive
gap $\Delta$ use $\adv=\Delta/(2hr)$ and finish as before.
\end{proof}

For example, if $p(n)/\log(B(n)+1)\ge c n^{-1+\eta}$ eventually,
then $\coNP\subseteq\NP/\poly$. Indeed take
$r=\lceil\log(2B(n))\rceil\le3\log(B(n)+1)$, choose
$n$ polynomial in $v+1$ with $c n^\eta\ge 200(v+1)$, and use
$t=\lfloor n/(v+1)\rfloor$. Then $tp(n)\ge 30r$,
$h\ge t/(2r)$, and the threshold is at most $4r/t$.
The argument also applies to projected lists with unrestricted
proof multiplicity. Alternatively an extra hash on the output gives
the same order of magnitude; the block proof specifies the finite
constant directly.

\section{Unique isolation: when the same test gives deterministic circuits}\label{sec:iterate}

Let $T(s,v)$ be the least size of a deterministic circuit deciding
satisfiability on all descriptions of length at most $s$ with at most
$v$ declared variables. We use a padded input encoding, so the circuit
can be applied at any shorter length. Exhaustive search gives
$T(s,v)\le\poly(s+v)2^v$. The output of the pruner in this section
must be ordinary.

\begin{lemma}[One query on the old half]\label{lem:detstep}
There exist fixed polynomials $P,Q$ such that if $n\ge t(v+1)$,
$t\ge1$, and $\Delta=p(n)-2/(t+2)>0$ at a guaranteed arity, then
\begin{equation}\label{eq:detstep}
 T(s,v)\le P(s+n+\Delta^{-1})\bigl(1+T(Q(s+n),t)\bigr).
\end{equation}
The description-length bound $Q(s+n)$ does not depend on the circuit
used to decide the query.
\end{lemma}
\begin{proof}
Use deterministic tests in Lemma~\ref{lem:minimax}. For a change in
slot $i=j+1$, fix the other slots and the old tag $c$ exactly as in
the proof of Theorem~\ref{thm:finite}. The set of parent solutions
with $b_i=c$ is already completely known to the test designer. It is
the same for either value of the changed slot, because the tag excludes
that slot. Hardwire the unique witnesses in the occupied fixed slots.
These are constants in the test, not in the parent.

Let $\psi$ map $j$ bits to the old half by using one bit to select
each of the first $j$ tagged pairs and the unique old choice in each
remaining block. This map is computed by multiplexers. Form the single
$t$-variable circuit
\[
        R(u)=D\bigl(\psi(u_1,\ldots,u_j)\bigr)
                    \wedge \bigwedge_{\ell=j+1}^t [u_\ell=0].
\]
Its satisfiability is exactly~\eqref{eq:hit}. In particular, no test
for uniqueness and no promise on the number of solutions of $R$ are
needed. The description of $R$ is produced using polynomially many
gates in $s+n$, including the enlargement for hash prefixes. It does
not contain a copy of the SAT solver. Thus we can use tests of size
$\poly(s+n)(1+T(Q(s+n),t))$. Include also the cases $j=0$ and $t=1$
using the same zero padding.

With $\adv=\Delta/4$, the identical comparison and summation
contradict~\eqref{eq:one}. The deterministic threshold has size linear
in the test size times a polynomial in $s+n+\Delta^{-1}$. Conjoin
the resulting separators over the fixed lists of hash prefixes and
negate the answer. All copies use only polynomial overhead outside the
solver, proving~\eqref{eq:detstep}.
\end{proof}

\begin{proof}[Positive direction of Theorem~\ref{thm:main}, part~\ref{item:iterate}]
Fix $C,J$ witnessing~\eqref{eq:iter}. For initial width $v_0=s$ put
$x=(s+1)^2$, and abbreviate $F=F_{x,C}$. Keep $x$ fixed even as
the descriptions grow. At current width $v$ set $y=(v+1)^2$.
While $y$ is above a fixed constant, select a minimizing arity
$n\in[y,x^C]$ and take
\[
 a=F(y)=f(n),\qquad t=4a,\qquad
 p(n)-\frac2{t+2}\ge\frac1{2a}.
\]
Since $f(n)=n^{o(1)}$, we have $4f(n)\le\sqrt n$ for all sufficiently
large $n$. Thus $t(v+1)\le n$. All choices may be hardwired.
By Lemma~\ref{lem:detstep} the new width is $t$, so its squared scale
is at most
\[
                   h(y)=25F(y)^2 .
\]
For large $y$, $h(y)\le25f(y)^2<y$. At bounded width use exhaustive
search. If $a$ is bounded by a fixed constant, one more step likewise
suffices. Otherwise, since $F(z)\le f(z)$ throughout the budget,
\[
       h(h(y))\le25 f(25a^2)^2\le a=F(y)
\]
for all sufficiently large $a$. The threshold here is independent of
$x$. Both $F$ and $h$ are nondecreasing in their argument, regardless
of the behavior of $f$. Consequently each two steps reduce the squared
scale to at most $F(y)$, unless the computation has already reached
bounded width. After at most $2J$ individual steps the scale is at most $\log x$
or bounded by a constant. If a bounded $a$ is encountered just before
stopping, its final step also has bounded cost in width.

Every arity and inverse gap used is polynomial in the initial $s$.
The description cap in~\eqref{eq:detstep} is enlarged by a fixed
polynomial only constantly many times, hence remains polynomial in
$s$. Exhaustive search now costs polynomial size, as do all preceding
steps. Therefore $T(s,s)=\poly(s)$, which gives the inclusion by
oracle circuit satisfiability completeness.
\end{proof}

Conversely, $\NP^O\subseteq\Pclass^O/\poly$ gives perfect nonuniform
ordinary pruning for all satisfiable inputs by the usual prefix search:
fix each successive bit to zero if a completion exists, and to one
otherwise, then conjoin equality to the resulting string with the input.
In the positive range this gives an equivalence, as in
Corollary~\ref{cor:projected} for projected outputs.

\section{Odd isolation: a two-sided transfer}\label{sec:parity}

This section proves Theorem~\ref{thm:parity-main}. It is
self-contained and uses its own minimax lemma, in which tests are
deterministic oracle circuits and the comparison is two-sided.

\subsection{Model, statement, and prior work}\label{sec:collapse-model}

Fix an oracle $A$; taking $A=\varnothing$ gives the ordinary model.
Use an explicit encoding of Boolean oracle circuits in which description length bounds the number of gates, declared input variables, and every oracle-query length. In particular oracle input wires are charged.
Universal evaluation of a circuit of description length at most $\ell$ has $\poly(\ell)$ oracle-circuit size: unroll the evaluation, including a query for each possible query length when simulating a variable description.
All logarithms are base two.

A \emph{pruning transformation} is a uniform randomized polynomial-time oracle algorithm, or more generally a nonuniform polynomial-size randomized oracle-circuit family, mapping a description $H$ to a description $I(H;\rho)$ on the same $n$ variables and satisfying
\[
 \Sol^A(I(H;\rho))\subseteq\Sol^A(H)
 \qquad\text{for every }H,\rho.
\]
Random-tape length, transformation size, and output-description length are polynomial in the input-description length.
In this section and in Section~\ref{sec:oracle-barrier}, a success guarantee $p(n)$ means odd success: the output has odd cardinality with probability at least $p(n)$ on the specified nonempty inputs, uniformly over their description lengths.
If pruning is guaranteed only on successful tapes, conjoining the output with $H$ restores perfect pruning without reducing this success probability.
An \emph{affine input} means a circuit whose accepted set is affine, regardless of how that circuit is presented.

Write $S_A(s,v)$ for the minimum size of an $A$-oracle circuit that decides satisfiability of valid descriptions of length at most $s$ with at most $v$ witness variables and rejects invalid ones. Whenever a circuit or transformation is applied at a fixed description length, shorter descriptions are first brought to that length by a canonical padded encoding, which does not change the accepted set.

\begin{theorem}[Inverse-polynomial excess]\label{thm:sharp}
Fix $c>0$. For every oracle $A$, each of the following is equivalent to
$\mathsf{NP}^A\subseteq\mathsf P^A/\mathsf{poly}$:
\begin{enumerate}
\item There is a polynomial-size pruning transformation with odd-survivor success at least $1/2+(n+2)^{-c}$ on every satisfiable oracle circuit, for all sufficiently large $n$.
\item Such a guarantee holds on every nonempty affine input.
\item Such a guarantee holds on every input with exactly two solutions.
\end{enumerate}
\end{theorem}

Dell et al.~\cite[Corollary~3.5(i)]{DKMW} prove the parity collapse for success above $2/3$ by an inverse polynomial in description length, and their Section~5 leaves $1/2<p\le2/3$ open. Theorem~\ref{thm:sharp} settles that range, and Proposition~\ref{prop:length-gap} gives the description-length version. The \emph{Limitations} discussion after their Theorem~3.4 concerns weaker one-/two-witness conditions, and their black-box bound concerns unique isolation rather than all-input parity pruning.

\subsection{Minimax and promise transfer}

\begin{lemma}[Finite two-distribution minimax]
\label{lem:minimax-self}
Let $Y,N\subseteq\{0,1\}^L$ be nonempty disjoint sets, let $t\ge1$ and
$0<\varepsilon\le1$, and put
\[
 q=\left\lceil32(L+2)\varepsilon^{-2}\right\rceil.
\]
At least one of the following holds:
\begin{enumerate}
\item There are distributions $\mu_Y$ and $\mu_N$, supported on $Y$ and $N$,
such that every deterministic $A$-oracle circuit $C$ of size at most $t$
satisfies
\begin{equation}
 \left|\Pr_{\mu_Y}[C=1]-\Pr_{\mu_N}[C=1]\right|\le\varepsilon.
 \label{eq:minimax-indist}
\end{equation}
\item An $A$-oracle circuit of size
\begin{equation}
 O\bigl(q(t+\log(q+2)+1)\bigr)
 \label{eq:minimax-separator}
\end{equation}
accepts every element of $Y$ and rejects every element of $N$.
\end{enumerate}
In particular, the absence of a separator of the size in \eqref{eq:minimax-separator} forces
the distributions in \eqref{eq:minimax-indist}.
\end{lemma}
\begin{proof}
The finite game has one column for each pair $(y,z)\in Y\times N$.
Its rows are all size-at-most-$t$ oracle circuits and their complements;
a complement costs at most one additional gate. The payoff of row $C$
on column $(y,z)$ is $C^A(y)-C^A(z)$.
A distribution on columns affects the payoff only through its two marginals.
If \eqref{eq:minimax-indist} is impossible, finite minimax therefore gives a distribution
$\mathcal D$ on rows such that, with
$f(x)=\mathbb E_{C\sim\mathcal D}C^A(x)$,
\[
 f(y)-f(z)>\varepsilon\qquad\text{for every }y\in Y,z\in N.
\]

Draw $q$ independent rows $C_1,\ldots,C_q$. For every fixed $x$, Hoeffding
bounds the probability that their mean differs from $f(x)$ by more than
$\varepsilon/4$ by $2\exp(-q\varepsilon^2/8)$.
A union bound over at most $2^L$ possible inputs gives failure probability
at most $2^{L+1}\exp(-4(L+2))<1$.
Hence some fixed list simultaneously approximates all these expectations.
For that list the least sum on $Y$ strictly exceeds the greatest sum on $N$.
A hardwired integer threshold on the sum separates the two classes.
Adding and thresholding $q$ bits costs $O(q\log(q+2))$ ordinary gates;
the list costs $q(t+1)$ oracle-circuit size. This proves \eqref{eq:minimax-separator}.
\end{proof}

\begin{lemma}[Witness atoms and hybrids]
\label{lem:atoms-hybrids}
Suppose $Y$ consists of uniquely satisfiable $A$-oracle descriptions on
exactly $v$ declared variables, $N$ consists of unsatisfiable such descriptions,
and \eqref{eq:minimax-indist} holds. Write $w(E)$ for the unique witness of $E\in Y$.
\begin{enumerate}
\item If the budget $t$ covers universal evaluation at a fixed point, then
\begin{equation}
 \Pr_{E\sim\mu_Y}[w(E)=x]\le\varepsilon
 \quad\text{for each }x\in\{0,1\}^v.
 \label{eq:witness-atom}
\end{equation}
Thus $M$ independent draws from $\mu_Y$ have pairwise distinct witnesses
except with probability at most $\binom M2\varepsilon$.
\item Let private randomness $\pi$ determine inactive positions
$J(\pi)\subseteq[M]$. Conditional on $\pi$, draw independent sources
$E_i\sim\mu_N$ at these positions and $E_i\sim\mu_Y$ elsewhere; draw
additional independent randomness $\rho$; and output
$Z=f(\pi,\rho,E_1,\ldots,E_M)\in\{0,1\}$.
For every $\pi,\rho$, every $i\in J(\pi)$, and every fixing of the other
sources in their possible supports, assume the function of $E_i$ obtained
from $f$ is computable by an $A$-oracle circuit of size at most $t$.
Let $Z'$ be the same experiment with every source drawn from $\mu_Y$.
Then
\begin{equation}
 |\mathbb EZ-\mathbb EZ'|
 \le\varepsilon\,\mathbb E|J(\pi)|
 \le\varepsilon\max_\pi|J(\pi)|.
 \label{eq:hybrid-bound}
\end{equation}
The possible supports for a fixed inactive source include both $Y$ and $N$,
as needed in intermediate hybrids.
\end{enumerate}
\end{lemma}
\begin{proof}
For (1), the test $E\mapsto E^A(x)$ rejects $N$ and accepts a member of $Y$
exactly when its unique witness equals $x$. Apply \eqref{eq:minimax-indist}. For independent
$E,E'\sim\mu_Y$, the probability of equal witnesses is
$\sum_x p_x^2\le\max_xp_x\le\varepsilon$; union-bound the pairs.
For (2), fix $\pi,\rho$ and replace the inactive sources one at a time.
After fixing all other sources, each replacement changes acceptance by at
most $\varepsilon$ by \eqref{eq:minimax-indist}. Average the fixed context and then sum the
$|J(\pi)|$ steps. Finally average $\pi,\rho$.
\end{proof}

The next lemma includes the affine-hashing proof of the Valiant--Vazirani promise transfer \cite{VV}.

\begin{lemma}[Witness-preserving promise transfer]
\label{lem:vv-self}
There are fixed polynomials $P_0,P_1$ with the following property.
For $s\ge v\ge1$, put $L=P_0(s+v+2)$.
Suppose an $A$-oracle circuit $D$ of size $T$ accepts every uniquely
satisfiable description of length $L$ on exactly $v$ declared
variables and rejects every unsatisfiable such description.
Its answers on descriptions with two or more witnesses are unrestricted.
Then
\begin{equation}
 S_A(s,v)\le P_1(s+v+2)(T+1).
 \label{eq:promise-transfer}
\end{equation}
\end{lemma}
\begin{proof}
Normalize every source $F$ to exactly $v$ variables by forcing its added
coordinates to zero, which preserves witness counts. Choose $j$ uniformly from $\{1,\ldots,v+1\}$, then choose a uniformly
random affine map $h:\mathbb F_2^v\to\mathbb F_2^j$, and restrict $F$
by conjoining $h(x)=0$.
For a fixed nonempty solution set of cardinality $a$, consider the choice
$j_*=\lceil\log a\rceil+1\le v+1$.
Conditional on $j=j_*$, if $X$ counts surviving solutions, pairwise independence
gives
\[
 \lambda:=\mathbb EX=a2^{-j_*}\in(1/4,1/2],\qquad
 \mathbb E[X(X-1)]\le\lambda^2.
\]
Indeed, a random affine map is pairwise independent, so
$\Pr[h(x)=0]=2^{-j_*}$ and $\Pr[h(x)=h(y)=0]=2^{-2j_*}$ for $x\ne y$.
Consequently
\begin{equation}
 \Pr[X=1]\ge\mathbb EX-\mathbb E[X(X-1)]
 \ge\lambda-\lambda^2\ge3/16.
 \label{eq:vv-isolation}
\end{equation}
Thus one random restriction leaves exactly one witness with probability
at least $3/[16(v+1)]$.

Take $r=16(s+2)(v+1)$ independent restrictions. The failure probability for one
satisfiable description is at most $\exp(-3r/[16(v+1)])=\exp(-3(s+2))$.
There are fewer than $2^{s+1}$ descriptions of length at most $s$.
The union bound is less than one, so there exists one fixed list of restrictions
such that every satisfiable source in the cap has a uniquely satisfiable
restriction among the list; it may depend on $A$.

Apply $D$ to every restriction and OR its answers. Restrictions of an
unsatisfiable input are unsatisfiable, so all answers are zero; a
satisfiable input has a uniquely satisfiable restriction, whose answer is
one, and arbitrary answers on multi-solution restrictions occur only for
satisfiable inputs.

All hashed and normalized descriptions have length at most
$P_0(s+v+2)$ after choosing a sufficiently large fixed $P_0$; pad them to exactly this common length before applying $D$.
For each restriction, the circuit contains one copy of $D$ and a
polynomial-size description builder. Thus its size is at most
\[
 16(s+2)(v+1)\bigl(T+\operatorname{poly}(s+v+2)\bigr),
\]
which is \eqref{eq:promise-transfer} for a fixed $P_1$; malformed
descriptions are rejected with the same overhead.
\end{proof}

\subsection{The pool hybrid and even-cardinality extension}

\begin{theorem}[Even-cardinality transfer]\label{thm:even}
Fix an oracle $A$ and a pruning transformation $I$.
Suppose that, for all sufficiently large $v$, the transformation has odd-survivor success at least $1/2+\gamma(v)$ on every $v$-variable input with exactly $k(v)$ solutions, at every description length, where
\[
 2\le k(v)\le2^v,\qquad k(v)\text{ is even},\qquad
 0<\gamma(v)\le\tfrac12.
\]
There is a constant $D$, depending only on the encoding and the transformation's polynomial resource bound, such that
\begin{equation}\label{eq:quant}
 S_A(s,v)\le\bigl(s+k(v)+\gamma(v)^{-1}\bigr)^D
\end{equation}
for all $s\ge v$ and sufficiently large $v$.
\end{theorem}

\begin{proof}
Fix $v$, abbreviate $k=k(v)$ and $\gamma=\gamma(v)$, and put
\[
 M=\left\lceil\frac{4k^2}{\gamma}\right\rceil,
 \qquad \varepsilon=\frac{\gamma}{4M^2}.
\]
Fix a source-description length $\ell\ge v$ large enough for the encodings below.
Let $Y$ and $N$ be the sets of valid $\ell$-bit descriptions with exactly $v$ declared variables having respectively one and zero solutions.
If either class is empty, a constant separator suffices; hence assume both are nonempty.
Choose a test budget $t=\poly(\ell,v,M)$, depending only on the resource bound of $I$, that covers universal source evaluation and the following operation: assemble a pool from $M$ sources, run $I$ with a fixed random tape, and evaluate its output on at most $k$ hardwired assignments.

Apply Lemma~\ref{lem:minimax-self}.
If it produces a separator, its size is
$\poly(\ell,v,M,\varepsilon^{-1})=\poly(\ell,v,k,\gamma^{-1})$, as required.
Otherwise obtain distributions $\mu_Y,\mu_N$ indistinguishable to advantage $\varepsilon$ by every admissible test.
We derive a contradiction.

Choose a uniform $k$-subset $B\subseteq[M]$.
Independently draw $E_i\sim\mu_Y$ for $i\in B$, and $E_i\sim\mu_N$ for $i\notin B$.
Form
\[
 H(x)=\bigvee_{i=1}^M E_i(x),\qquad x\in\F_2^v,
\]
using a fixed padded layout that does not reveal $B$.
Run $I$ on $H$, and let $W_B$ be the set of distinct witnesses of the active sources.
Let $Z$ be the parity of the number of points of $W_B$ accepted by the output; this is a proof statistic, and the witnesses need not be efficiently findable.

Lemma~\ref{lem:atoms-hybrids} bounds active-witness collisions by $\binom k2\varepsilon$.
Outside that event, $H$ has exactly $k$ solutions, and pruning makes $Z$ equal to the total output parity.
Hence
\begin{equation}\label{eq:pool-lower}
 \mathbb E Z\ge\tfrac12+\gamma-\binom k2\varepsilon.
\end{equation}
Replace the inactive sources one at a time by independent $\mu_Y$ sources.
For each replacement, condition on $B$, all other descriptions, the active witnesses, and the random tape of $I$.
The statistic is now an admissible oracle-circuit test of the varying inactive description: its hardwired active witnesses do not depend on that source.
Therefore the final statistic $Z'$ satisfies
\begin{equation}\label{eq:pool-hybrid}
 \mathbb E Z'\ge\mathbb E Z-(M-k)\varepsilon.
\end{equation}

At the final distribution, all $E_i$ are independent $\mu_Y$ samples and are independent of $B$.
Except with probability $\binom M2\varepsilon$, their witnesses are pairwise distinct.
Fix such a tuple and the random tape, and let $T\subseteq[M]$ index the retained witnesses.
For $k$ independent uniform draws from $[M]$, the probability of odd membership in $T$ is
\[
 \frac{1-(1-2|T|/M)^k}{2}\le\frac12,
\]
because $k$ is even.
Coupling these draws with a uniform $k$-subset changes the probability by at most $\binom k2/M$.
Thus
\begin{equation}\label{eq:pool-upper}
 \mathbb E Z'\le\tfrac12+\frac{k(k-1)}{2M}+\binom M2\varepsilon.
\end{equation}
Combining the three inequalities, and using $M\ge k$, gives
\[
 \gamma\le
 \frac{k(k-1)}{2M}
 +\left(\binom k2+M-k+\binom M2\right)\varepsilon
 \le\frac{\gamma}{8}+M^2\varepsilon
 =\frac{3\gamma}{8},
\]
a contradiction.

The separator alternative therefore holds for every sufficiently large $\ell$.
Take $\ell=\poly(s+v)$ large enough for the hashed descriptions in Lemma~\ref{lem:vv-self}.
That lemma, after extending circuits with fewer than $v$ inputs by new inputs forced to zero, gives
$S_A(s,v)\le\poly(s,v,k,\gamma^{-1})$, proving \eqref{eq:quant}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
The first condition implies the second, which implies the third because every two-point subset of $\F_2^n$ is an affine line.
Theorem~\ref{thm:even} with $k(v)=2$ and
$\gamma(v)=(v+2)^{-c}$ gives polynomial-size oracle circuits for circuit satisfiability, hence for $\mathsf{NP}^A$; finitely many small lengths are handled by exhaustive search.

Conversely, if $\mathsf{NP}^A\subseteq\mathsf P^A/\mathsf{poly}$, successive prefix restrictions with polynomial-size satisfiability circuits find a witness of every satisfiable input, and returning its singleton predicate gives a deterministic pruner with success one.
\end{proof}

\begin{lemma}[Relativization of the collapse]\label{lem:collapse-relativizes}
The quantitative bound in Theorem~\ref{thm:even}, the equivalences in
Theorem~\ref{thm:sharp}, and the description-length extension below hold relative to every fixed oracle $A$.
No ordinary-circuit separation theorem or unique-isolation collapse is needed.
\end{lemma}
\begin{proof}
For minimax, bounded-size oracle circuits form a finite set of tests once $A$ is fixed. Complementation, sampling, and a threshold of their outputs preserve the same oracle and the polynomial size bounds.
The witness-atom test evaluates a source at a fixed assignment using universal $A$-oracle evaluation; its acceptance probability is exactly that witness's atom.
For the pool hybrid, condition on every source other than the varying inactive one, the known active witnesses, and the pruning tape.
Pool assembly, the pruning transformation, and output evaluation compose to an $A$-oracle circuit of the stated test budget.
Thus each replacement loses at most $\varepsilon$ without ever exposing the varying source's witness.
Finally, affine hashing adds ordinary Boolean gates to an oracle circuit and leaves its oracle gates intact.
It preserves emptiness for every seed and isolates each nonempty accepted set with the probability proved in Lemma~\ref{lem:vv-self}.
The fixed list of hash seeds and the OR of promise-separator outputs are ordinary circuit composition with $A$-oracle gates.
The argument also applies to the short-parent pools used below.
Every step therefore uses the same arbitrary $A$, with no unrelativized computational assumption.
\end{proof}

\subsection{Quantitative and description-length extensions}

\begin{remark}
Evenness of $k$ is necessary: the identity transformation succeeds with probability one on inputs promised to have an odd number of witnesses.
For $k>2$, the pool need not be affine; the affine-input consequence above uses only $k=2$.
\end{remark}

\begin{corollary}[Success-excess ladder]\label{cor:ladder}
Odd-survivor success $1/2+\gamma(v)$ on every two-solution input gives
\[
 S_A(s,v)\le(s+\gamma(v)^{-1})^{O(1)}.
\]
For polynomial-length descriptions, an excess $2^{-(\log v)^a}$ gives circuit size
$2^{O((\log v)^a)}$ for fixed $a\ge1$; an excess $2^{-v^\alpha}$ gives
$2^{O(v^\alpha)}$ for fixed $0<\alpha<1$.
The constants depend on the transformation's resource bound.
\end{corollary}

The guarantee above is measured in witness length uniformly over description length.
Its even-cardinality proof can call the pruner on descriptions polynomial in $\gamma(v)^{-1}$.
For all-input guarantees the following alternative keeps those descriptions short.

\begin{lemma}[Parity equalizer]\label{lem:equalizer}
Choose $B$ uniformly among the nonempty subsets of $[M]$. For every nonempty $T\subseteq[M]$,
\[
 \Pr[\,|B\cap T|\text{ is odd}\,]
 =q_M:=\frac{2^{M-1}}{2^M-1}
 =\frac12+\frac{1}{2(2^M-1)}.
\]
For $T=\varnothing$ the probability is zero.
\end{lemma}
\begin{proof}
The map $a\mapsto\sum_{i\in T}a_i$ is a nonzero linear functional on $\F_2^M$, so exactly $2^{M-1}$ vectors map to one. None is the zero vector.
\end{proof}

\begin{proposition}[Short-parent parity transfer]\label{prop:short}
Fix the oracle $A$. Suppose success $1/2+\gamma(v)$ holds on every satisfiable $v$-variable input. The bound in Corollary~\ref{cor:ladder} has a proof that calls $I$ only on parents with description length
\[
 \poly\bigl(s+v+\log(1/\gamma(v))\bigr).
\]
In particular these parents have polynomial length in $v$ when $s=\poly(v)$ and $\log(1/\gamma(v))=\poly(v)$.
\end{proposition}
\begin{proof}
Write $\gamma=\gamma(v)$. Use Lemmas~\ref{lem:minimax-self}, \ref{lem:atoms-hybrids}, and \ref{lem:vv-self} with the same pool test, now with the active set $B$ uniform among nonempty subsets and
\[
 M=\left\lceil\log(1+2/\gamma)\right\rceil,
 \qquad \varepsilon=\frac{\gamma}{4M^2}.
\]
The mixed parent is always satisfiable, including collisions, so its test acceptance is at least $1/2+\gamma$. The hybrid loses at most $M\varepsilon$. At the all-positive end, after excluding witness collisions of probability at most $\binom M2\varepsilon$, Lemma~\ref{lem:equalizer} bounds acceptance by $q_M\le1/2+\gamma/4$. Hence
\[
 \frac12+\gamma
 \le q_M+\left(M+\binom M2\right)\varepsilon
 \le\frac12+\frac{\gamma}{2},
\]
a contradiction. The explicit minimax and promise-transfer bounds again cost $\poly(s,\gamma^{-1})$. The pool itself has only $O(\log(1/\gamma))$ sources, establishing the parent-length claim. The larger minimax separator is not part of the input to $I$.
\end{proof}

The exact uniform distribution on nonempty subsets is only an auxiliary proof distribution; it need not be sampled by the pruning transformation. Thus no issue of bounded random tapes arises in Lemma~\ref{lem:equalizer}.

\begin{proposition}[All-input description-length version]\label{prop:length-gap}
Fix the oracle $A$. Suppose a polynomial-size same-variable pruner succeeds with odd cardinality with probability at least
\[
 \frac12+(L+2)^{-c}
\]
on every satisfiable circuit description of length $L$, for some fixed $c>0$. Then $\mathsf{NP}^A\subseteq\mathsf P^A/\mathsf{poly}$.
\end{proposition}
\begin{proof}
For each fixed declared arity $v\le\ell$, use the nonempty-subset pool of Proposition~\ref{prop:short}, with sources padded to length $\ell$ and $M=\lceil K\log(\ell+2)\rceil$ sources, where $K$ is a sufficiently large fixed constant. Empty promise classes again have constant separators. The parent description has length at most $(\ell+2)^d$ for a fixed $d$, after increasing $d$ to absorb constants. The exponent can be chosen independently of the eventual fixed $K$: for each fixed $K$, one has $M\le\ell$ for all sufficiently large $\ell$, so the same polynomial pool-length bound in $\ell,v,M$ supplies such a $d$. Only the starting length depends on $K$.

The guaranteed excess on every mixed parent is therefore at least
$\gamma_\ell=(\ell+2)^{-b}$ for a fixed $b>dc$ and all sufficiently large $\ell$. Choose $K>b+3$. Then
\[
 q_M-\frac12=\frac{1}{2(2^M-1)}<\frac{\gamma_\ell}{4}.
\]
Set $\varepsilon=\gamma_\ell/(4M^2)$. The same hybrid contradiction as in Proposition~\ref{prop:short} applies. Its test size and $\varepsilon^{-1}$ are polynomial in $\ell$, so minimax gives polynomial-size unique-versus-unsatisfiable separators. Lemma~\ref{lem:vv-self}, with polynomially bounded witness length, gives $\mathsf{NP}^A\subseteq\mathsf P^A/\mathsf{poly}$.
\end{proof}

This description-length extension assumes success on every satisfiable input; no corresponding two-solution-only statement is claimed here.

\subsection{A conditional exponential upper bound at polynomial description length}\label{sec:nueth}

For clarity, the hypothesis here is \emph{nonuniform} ETH, not ordinary ETH.
Our transfer constructs nonuniform circuits, even when the given pruner is
uniform. Throughout this subsection the oracle is empty and
$S(s,n):=S_{\varnothing}(s,n)$.

Let $\mathcal C_n$ be the set of clauses of width at most three over
$x_1,\ldots,x_n$, with a clause represented by a set of literals.
Include the empty clause if desired. Then $|\mathcal C_n|=O(n^3)$.
Use the incidence vector $z\in\{0,1\}^{\mathcal C_n}$ to represent
\[
 F_z(x)=\bigwedge_{C\in\mathcal C_n}\bigl(\neg z_C\vee C(x)\bigr).
\]
Write $\mathsf C_3(n)$ for the smallest size of a Boolean circuit deciding
whether $F_z$ is satisfiable. This canonical encoding is polynomially
interconvertible with a list of distinct clauses of length
$O(n^3\log(n+2))$; repetitions and tautological clauses are immaterial.
There is a fixed integer $d_0$ such that, for all sufficiently large $n$,
every $F_z$ has a circuit description of length at most
$s(n)=\lceil n^{d_0}\rceil$, on exactly the same $n$ witness variables.
The map from $z$ to this description has polynomial circuit size.
No Tseitin variables are introduced.

We use the following precise infinitely-often hypothesis:
\begin{equation}
 \exists\delta>0\quad
 \mathsf C_3(n)\ge2^{\delta n}
 \quad\text{for infinitely many }n.
 \label{eq:nueth-io}
\end{equation}
This is equivalent to saying that $n$-variable 3-SAT has no circuit family
of size $2^{o(n)}$: the latter fails exactly when
$\log\mathsf C_3(n)/n\to0$.
This circuit formulation of nonuniform ETH, with $n$ counting variables,
is used for example by Bennett and Peikert
\cite[Section~2.6]{BP2020NUETH}.
It must not be silently strengthened to a lower bound holding at every
sufficiently large $n$.

\begin{lemma}[Finite-scale short-parent transfer]
\label{lem:local-short-transfer}
There is a fixed polynomial $P$, depending only on the circuit encoding,
such that the following holds. For every polynomial-size pruning
transformation $I$, there is a polynomial $R_I$ with this property:
for every $s\ge n\ge1$ and $0<\gamma\le1/2$, if
\begin{equation}
 \Pr_\rho[|\Sol(I(H;\rho))|\text{ is odd}]
 \ge\frac12+\gamma
 \label{eq:local-guarantee}
\end{equation}
for every satisfiable $H$ on exactly $n$ declared variables with
\[
 |H|\le P\bigl(s+n+\log(1/\gamma)+2\bigr),
\]
then
\begin{equation}
 S(s,n)\le\gamma^{-2}
       R_I\bigl(s+n+\log(1/\gamma)+2\bigr).
 \label{eq:local-gamma-square}
\end{equation}
No success guarantee is needed at another arity or on longer descriptions.
\end{lemma}
\begin{proof}
Take source length $\ell=P_0(s+n+2)$ from
Lemma~\ref{lem:vv-self}, and put
\[
 M=\left\lceil\log(1+2/\gamma)\right\rceil,
 \qquad \eta=\frac{\gamma}{4M^2}.
\]
The nonempty-subset pool proof of Proposition~\ref{prop:short} uses only
parents on the same $n$ variables, each formed by disjoining $M$ sources
of length $\ell$ in a common padded layout. Their description lengths
are bounded by a fixed polynomial in $\ell+n+M$.
Since $M=O(1+\log(1/\gamma))$, a fixed $P$ as in the statement bounds
every parent. This bound is independent of $I$: the output of $I$ and
the hybrid test are never placed inside the parent passed to $I$.

For completeness, if the hard distributions of
Lemma~\ref{lem:minimax-self} existed, the mixed pool would always be
satisfiable and its private parity statistic would have mean at least
$1/2+\gamma$ by the local hypothesis. The hybrid loses at most $M\eta$.
At the all-positive endpoint, all source witnesses are distinct except
with probability $\binom M2\eta$, and the parity equalizer bounds the
mean, outside this event, by
\[
 q_M=\frac12+\frac1{2(2^M-1)}\le\frac12+\frac\gamma4.
\]
Consequently
\[
 \frac12+\gamma
 \le q_M+\left(M+\binom M2\right)\eta
 \le\frac12+\frac\gamma2,
\]
a contradiction. Empty source classes admit a constant separator.

Track the cost of the separator rather than absorbing all dependence on
$\gamma$ into an unspecified polynomial. The hybrid test budget is
$t=\operatorname{poly}_I(\ell+n+M)$, because it runs $I$ once and
evaluates its output on at most $M$ hardwired witnesses.
Lemma~\ref{lem:minimax-self} uses
\[
 q=O((\ell+2)\eta^{-2})
   =\gamma^{-2}\operatorname{poly}(\ell+M)
\]
tests. Moreover
$\log(q+2)=O(\log(\ell+2)+\log(1/\gamma)+\log(M+2))$.
Its separator size $O(q(t+\log(q+2)+1))$ is therefore
\[
 \gamma^{-2}\operatorname{poly}_I(\ell+n+\log(1/\gamma)).
\]
The promise transfer multiplies this by a polynomial in $s+n$.
Substituting the fixed polynomial source cap $\ell=P_0(s+n+2)$ yields
\eqref{eq:local-gamma-square}. Every success assumption in this proof was
made at the one chosen arity $n$ and within the stated parent-length cap.
\end{proof}

\begin{theorem}[NUETH forces exponentially small worst-case excess]
\label{thm:nueth-parity}
Fix $\delta>0$ and a set $\mathcal H$ of input arities such that
\[
 \mathsf C_3(n)\ge2^{\delta n}\qquad(n\in\mathcal H).
\]
For any fixed $\varepsilon$ with $0<2\varepsilon<\delta$, there is a
fixed integer $b$ such that, for every polynomial-size pruning
transformation $I$ and every sufficiently large $n\in\mathcal H$, there
is a satisfiable circuit $H$ on exactly $n$ variables, of description
length at most $n^b$, for which
\begin{equation}
 \Pr_\rho[|\Sol(I(H;\rho))|\text{ is odd}]
 <\frac12+2^{-\varepsilon n}.
 \label{eq:nueth-bad-input}
\end{equation}
The starting arity may depend on $I$. The constants $\varepsilon$ and
$b$ need not depend on $I$.
In particular, \eqref{eq:nueth-io} implies such counterexamples for
infinitely many arities for every fixed pruner.
If the exponential circuit lower bound holds for all sufficiently large
arities, the counterexamples occur at every sufficiently large arity.
\end{theorem}
\begin{proof}
Let $\gamma_n=2^{-\varepsilon n}$ and $s(n)=\lceil n^{d_0}\rceil$ as above.
The parent-length cap in Lemma~\ref{lem:local-short-transfer} is
\[
 P\bigl(s(n)+n+\varepsilon n+2\bigr)\le n^b
\]
for a fixed $b$ and all sufficiently large $n$. Since $P$ and $d_0$ are
independent of $I$, so is $b$. For fixed $\varepsilon$, its coefficient
affects only the starting length; one can choose the exponent $b$
independently of $\varepsilon$ as well.

If every satisfiable $n$-variable input of length at most $n^b$ satisfied
the reverse weak inequality to \eqref{eq:nueth-bad-input}, then the local
lemma, composed with the polynomial-size map $z\mapsto F_z$, would give
\[
 \mathsf C_3(n)
 \le 2^{2\varepsilon n}\,n^{O_I(1)}
 =2^{(2\varepsilon+o(1))n}.
\]
For the fixed $I$, this is strictly smaller than $2^{\delta n}$ for every
sufficiently large $n$, contradicting the assumed lower bound at
$n\in\mathcal H$. Negating the local guarantee produces a satisfiable
counterexample at exactly this arity and within exactly the stated
polynomial description cap.
\end{proof}

\begin{remark}[Quantifiers and what ``exponential scale'' means]
Under nonuniform ETH one may choose, for example,
$\varepsilon=\delta/4$, independently of the fixed pruner.
An all-input eventual guarantee of excess $2^{-o(n)}$ is therefore
impossible, while the unconditional construction in Section~\ref{sec:baseline}
attains excess $2^{-n-2}$.
This is conditional optimality of the exponential \emph{scale} for a
fixed pruner's eventual worst-case guarantee. It is not a matching
pointwise theorem: under \eqref{eq:nueth-io}, the upper bound is only
infinitely often, it concerns some hard input rather than every input,
and it does not determine the best exponential constant.
The order of quantifiers is essential: $\forall I\,\exists n_0(I)$,
not a single starting length valid simultaneously for every polynomial
pruner. Taking a separate supremum over all polynomial-size procedures
at each fixed arity would allow a different hardwired procedure at each
arity and is not what is bounded here.
This is a conditional consequence of the short-parent transfer; it does
not close the unconditional excess gap.
\end{remark}

\subsection{An unconditional construction}\label{sec:baseline}

We record the constructive endpoint of the remaining gap: a positive exponential excess. It is included with its proof to make the gap precise; no priority claim over the classical parity-isolation literature is made. Identify $\{0,1\}^n$ with $[N]=\{0,\ldots,N-1\}$, where $N=2^n$. The construction combines one witness probe with the following field mask, which makes no membership queries.

\begin{lemma}[Uniform bounded-time near-half masks]
\label{lem:bb-uniform-mask}
For every \(n\ge1\) and \(N=2^n\), a uniform randomized algorithm using a bounded number
of steps and random bits polynomial in \(n\) outputs a Boolean predicate
\(h:[N]\to\{0,1\}\) of polynomial description length and evaluation time,
such that for every nonempty \(S\subseteq[N]\),
\begin{equation}
 \Pr\!\left[\bigoplus_{x\in S}h(x)=1\right]
 \ge \frac12-\frac{1}{8N}.
 \label{eq:bb-uniform-mask}
\end{equation}
\end{lemma}

\begin{proof}
Set
\[
 \ell=2n+3,\qquad Q=2^\ell=8N^2,\qquad
 R=4\ell(n+10).
\]
Draw \(R\) independent uniformly random monic degree-\(\ell\) polynomials
over \(\F_2\), and deterministically test their irreducibility.
Use the first irreducible polynomial found to represent \(\F_Q\).
If none is found, output the identically zero predicate.

Here are explicit bounds for this preliminary step.
If \(I_j\) denotes the number of monic irreducible degree-\(j\)
polynomials over \(\F_2\), the factorization of \(X^{2^\ell}-X\) gives
\[
 2^\ell=\sum_{j\mid\ell}jI_j.
\]
Since \(jI_j\le2^j\) and every proper divisor of \(\ell\) is at most
\(\lfloor\ell/2\rfloor\),
\[
 \ell I_\ell
 \ge 2^\ell-\sum_{j=1}^{\lfloor\ell/2\rfloor}2^j
 \ge 2^{\ell-1}.
\]
Thus the irreducibility probability is at least \(1/(2\ell)\), and failure
of all trials has probability at most
\begin{equation}
 \varepsilon_{\mathrm{field}}
 \le \left(1-\frac1{2\ell}\right)^R
 \le e^{-2(n+10)}
 < \frac1{16N}.
 \label{eq:bb-field-failure}
\end{equation}
For a completely elementary irreducibility test, compute
\(\gcd(f,X^{2^i}-X)\) for \(1\le i\le\lfloor\ell/2\rfloor\), using repeated
squaring modulo \(f\).
A reducible degree-\(\ell\) polynomial has an irreducible factor of degree
at most \(\ell/2\), detected by one of these gcds.
An irreducible polynomial passes every test.
This uses polynomially many bit operations.

Conditional on finding a field representation, choose independent uniform
\(a,b\in\F_Q\) and set
\[
 h(x)=\Tr_{\F_Q/\F_2}(b\,a^x),
 \qquad a^0=1\text{ also when }a=0.
\]
For nonempty \(S\), the polynomial
\(P_S(X)=\sum_{x\in S}X^x\) is nonzero and has degree at most \(N-1\).
The retained parity is \(\Tr(bP_S(a))\).
When \(P_S(a)\ne0\), it is a uniform bit over \(b\), since multiplication
by \(P_S(a)\) is invertible and the trace is a nonzero linear functional.
For the latter assertion, \(\ell\) is odd, so \(\Tr(1)=1\).
When \(P_S(a)=0\), the parity is zero.
The root bound therefore gives, uniformly over the field representation,
\[
 \Pr[\text{odd}\mid\text{a field was found}]
 \ge\frac12-\frac{N-1}{2Q}
 \ge\frac12-\frac1{16N}.
\]
Together with \eqref{eq:bb-field-failure}, this implies
\[
 \Pr[\text{odd}]
 \ge \frac12-\frac1{16N}-\varepsilon_{\mathrm{field}}
 \ge\frac12-\frac1{8N}.
\]
The \(R\ell+2\ell=O(n^3)\) random bits are bounded in number.
The defining polynomial and \(a,b\) have \(O(n)\) bits.
Exponentiation uses the \(n\)-bit representation of \(x\), and field and
trace operations take polynomial time.
The failure output is also a valid predicate.
\end{proof}

The same field construction with $Q=2^m$ has success at least
$1/2-(2^n-1)/(2Q)$ and resources polynomial in $n+m$, so approaching
$1/2$ from below with exponentially small error is inexpensive.

\begin{proposition}\label{prop:baseline}
There is a uniform randomized polynomial-time pruning transformation with success at least
\[
 \frac12+2^{-n-2}
\]
on every satisfiable circuit with $n\ge1$ witness variables.
\end{proposition}
\begin{proof}
Sample a uniform point $x_0\in\{0,1\}^n$ and evaluate $H(x_0)$. If it is
one, output the singleton predicate $[x=x_0]$. Otherwise output $H\wedge h$
for an independent mask $h$ from Lemma~\ref{lem:bb-uniform-mask}.
Both branches prune perfectly and use the same $n$ witness variables.
With $r=|S|/N\ge1/N$, the success probability is at least
\[
 r+(1-r)\left(\frac12-\frac1{8N}\right)
 \ge\frac12+\frac1{2N}-\frac1{8N}
 \ge\frac12+\frac1{4N}.
\]
The exceptional event of failing to find a field representation produces
an empty fallback and is already included in the mask lemma's bound. All
resources are polynomial in the input description length.
\end{proof}

The first branch inspects the input circuit at one point. The resulting construction is not an oblivious filter distribution independent of $H$. This distinction prevents a mistaken inference about exact-half small-bias spaces.

The construction attains excess $2^{-n-2}$ unconditionally, whereas inverse-polynomial excess forces the collapse in Theorem~\ref{thm:sharp}.
Theorem~\ref{thm:nueth-parity} bounds the possible eventual guarantee at the exponential scale under nonuniform ETH.
Theorem~\ref{thm:irregular-dichotomy} classifies relativizing collapse implications but does not supply an ordinary construction above the exponential endpoint.
The unconditional ordinary gap remains open.

\section{Unique isolation: when the polynomial-window condition fails}
\label{sec:oracle-window}

We use the usual Boolean oracle model, charging for the input wires of
oracle gates. A circuit description of length $\ell$ has at most $\ell$
input variables, gates and wires up to an inessential change of encoding;
in particular no query has length greater than $\ell$. The pruner and
the circuit it returns both have access to the same oracle, as do
the input circuits.

\begin{theorem}[Bad windows admit a relativized counterexample]
\label{thm:oracle-bad-windows}
Let $p:\mathbb N\to[0,1]$. Suppose that for every fixed integer $K\ge 1$
there are arbitrarily large integers $u$ such that
\begin{equation}\label{eq:oracle-bad-window}
       n p(n)\le u \qquad (u\le n\le u^K).
\end{equation}
There exists a single Boolean oracle $A$ relative to which
\[
   \coUP^{A}\not\subseteq\mathsf{NP}^{A}/\mathrm{poly},
\]
yet a uniform randomized polynomial-time oracle pruner, returning
deterministic oracle circuits, isolates with probability at least $p(n)$
on \emph{all} satisfiable oracle circuits on $n$ variables, for every
$n\ge1$ and uniformly over description length. The output is always a subpredicate of its input.
Neither $p$ nor the locations of the windows need be computable.
\end{theorem}

In particular, the theorem applies to every prescribed
$p(n)=g(n)/n$ with $g(n)=n^{o(1)}$ (clipped at one if needed):
for fixed $K$ use $g(n)\le n^{1/(2K)}$ eventually.
The windows may be arbitrarily far apart, and the guarantee may be one
at every length outside them. The oracle depends on the prescribed
guarantee. This is a barrier to a relativizing implication to
$\mathsf{coNP}\subseteq\mathsf{NP}/\mathrm{poly}$, and hence also to one
to $\mathsf{NP}\subseteq\mathsf P/\mathrm{poly}$. We give a direct
nondeterministic circuit lower bound first, then strengthen the
construction to preserve an infinite polynomial hierarchy. The direct proof is needed for the
stronger $\coUP$ separation.

\paragraph{Idea.}
An oracle helper reduces an arbitrary satisfying set to a small nonempty
list. If it could always give just one point, it might reveal whether a
hard row of the oracle is empty. Instead, it keeps one point per sequence
of unexpected positive rows encountered while evaluating the input.
Each unexpected hit shrinks the set of possible assignments, while
only the short row index needs to be recorded. The delicate part is that
membership in the resulting list must itself have low query complexity
in the hard table, even when the circuit being pruned makes helper queries.

\begin{lemma}[Compressing positive transcripts]
\label{lem:oracle-compress}
Let a table $B$ have $m=2^r$ rows, each empty or containing a single
one at a column in $\{0,1\}^b$. Let $H^B(x)$, $x\in\{0,1\}^n$, be a
family of deterministic decision trees, fixed independently of $B$,
making at most $Q\ge1$ adaptive bit queries to the table on every such
table. For an integer $h\ge1$ there is a deterministic selector
$R^B(x)\le H^B(x)$ preserving nonemptiness, such that
\[
   |\{x:R^B(x)=1\}|\le \sum_{a=0}^{\lfloor n/h\rfloor} 2^{ra}.
\]
On each input its decision tree makes at most
$C(m+1)^2\,2^h Q$ table queries for an absolute constant $C$.
There is no bound on computation between queries.
\end{lemma}

\begin{proof}
Identify a table with its set of positive addresses. For a candidate $x$
construct a signature $\sigma_B(x)$ as follows. Start with
$X=\{0,1\}^n$, $T=\varnothing$, and an empty signature. Maintain $x\in X$
and $T\subseteq B$. For each $y\in X$ simulate its tree on $T$, answering
zero at all addresses outside $T$. These simulations do not query $B$.
Call an address frequent if it occurs on the simulated paths of at least
$2^{-h}|X|$ candidates. There are at most $2^h Q$ frequent addresses.
Query them all in $B$ and, if any new positives were found, add all of
them to $T$ and restart with the same $X$.

When no frequent address yields a new positive, compare the actual path
on $x$ with the simulated one, stopping at the first discrepancy. If they coincide, terminate, recording
also the final $T$. Otherwise their first discrepancy is a positive
address $a=(i,w)$ in $B\setminus T$ queried on the simulated path.
Append its row $i$ to the signature. Restrict $X$ to the candidates whose
\emph{old simulated path} queried $a$, add $a$ to $T$, and restart.
The restriction keeps $x$ and shrinks $|X|$ by a factor greater than
$2^h$. Hence the signature has at most $\lfloor n/h\rfloor$ entries.
There are at most $m+1$ rounds in total, since each nonterminal round
adds a positive. The cost of this procedure, including evaluating $H^B(x)$,
is $O((m+1)2^h Q)$.

Two facts make it possible to choose a representative.
First, in a fixed table $B$, all candidates with the same signature
$\sigma$ finish with the same $T=T_\sigma$. Indeed, all frequent-query
rounds are deterministic given $X,T,B$, and each recorded row determines
its unique positive address; the update of $X$ uses only that address,
not the identity of the candidate or the location of its first discrepancy.
Second, if $\sigma_B(y)=\sigma$, then for every
$T_\sigma\subseteq U\subseteq B$,
\begin{equation}\label{eq:oracle-stability}
       \sigma_U(y)=\sigma,\qquad H^U(y)=H^B(y).
\end{equation}
All positive replies used on $y$ are in $T_\sigma$ (stop each comparison
at its first discrepancy), and all negative replies remain negative.
Thus the computation is unchanged.

Reject immediately if $H^B(x)=0$. Otherwise let $\sigma=\sigma_B(x)$
and $U=T_\sigma$. Using only the known $U$, find the lexicographically
first $y$ satisfying
\[
       H^U(y)=1,\qquad \sigma_U(y)=\sigma,
\]
where the signature is recomputed from scratch on table $U$. This search
is free in table queries. By \eqref{eq:oracle-stability}, every true
accepting candidate of signature $\sigma$, including $x$, is eligible.
Verify the two conditions on $B$. If they hold, $y$ is necessarily the
least true accepting candidate of that signature; accept exactly if $x=y$.
If verification fails, the computations on $U$ and $B$ must differ at
some first query, revealing a new positive of $B\setminus U$. Add it to
$U$ and repeat. The verification requires at most $m+1$ attempts. This
proves the cost bound and selects exactly one accepting representative
per realized accepting signature.
\end{proof}

\subsection{The oracle and its uniform pruner}
Choose successively bad windows $[u_j,u_j^{4j}]$ from
\eqref{eq:oracle-bad-window}, taking the starting points as large as
needed, with $u_j\ge 2^j$ and $u_{j+1}>u_j^{4j}$. Write
\[
 v_j=u_j^4,\qquad r_j=u_j,\qquad m_j=2^{r_j},\qquad
 b_j=\lfloor v_j/2\rfloor,\qquad h_j=\lfloor v_j^{4/5}\rfloor .
\]
At oracle strings of length $v_j$ with a reserved prefix put the ground
table $B_j$ of $m_j$ rows and $2^{b_j}$ columns, using fixed padding.
At each length $v$ the row and column fields in the reserved format
have widths $\lfloor v^{1/4}\rfloor$ and $\lfloor v/2\rfloor$; off the
stage lengths, all such bits are zero.
These tables, each with at most one positive per row, are the only
free choices. Distinct prefixes at length
$L=(\ell+2)^2$ encode helper queries on descriptions $H$ of length
$\ell$, candidates $x$, and control bits; the quadratic padding leaves
room for all fields. Fixed conventions cover the finitely many small
lengths. Unused or malformed addresses are zero.

Define helpers inductively in order of increasing query length $L$.
Their input circuits can access only shorter strings. At lengths outside
all intervals $[v_j,v_j^j]$, return the characteristic function of the
lexicographically first satisfying point of $H^A$, or the zero predicate
if there is none. At lengths in $[v_j,v_j^j]$, regard earlier ground
tables as fixed and expand $H^A(x)$ into a decision tree on $B_j$.
Queries to a shorter helper within this interval are answered by its
already defined decision tree on $B_j$; shorter queries below $v_j$ have
fixed answers. Future ground tables are inaccessible. Apply
Lemma~\ref{lem:oracle-compress} to this tree with $h=h_j$ and return
the resulting selector bit. The simulations of a hypothetical subtable
$U$ in the lemma always evaluate these same trees on $U$, including
all nested helper computations. In particular no truth table depending
on the actual $B_j$ is supplied free of charge to such a simulation.
At every length the control bits give the binary encoding of a bound
$k$ on the base-two logarithm of the number of retained points, namely
\[
 k=\begin{cases}
 0,&\text{outside these intervals or if }n<h_j,\\
 \min\{n,1+r_j\lfloor n/h_j\rfloor\},&\text{otherwise in interval }j .
 \end{cases}
\]
This bound follows by summing the geometric series of the lemma.
The controls are independent of all ground table contents.

\paragraph{The uniform pruner.}
Read $k$ via the control bits. If $k=0$, use the selector directly.
Otherwise intersect the selector with a random affine hash to zero.
Choose the number of rows from $1,\ldots,k+1$ with each probability
at least $1/(2(k+1))$, using a rounded power-of-two range reduced
modulo $k+1$. For a nonempty set of at most $2^k$ points, some row
count gives expected survivors in $(1/4,1/2]$; pairwise independence
then gives probability at least $3/16$ of exactly one survivor at that
count. Thus success is at least $3/(32(k+1))$. Conjoin the original
input if desired. The constructed circuit uses a padded helper gate
and polynomially many ordinary gates, and the construction is uniform
polynomial time in $\ell$.

In the only case where success need be less than one,
$h_j\le n\le L\le u_j^{4j}$, so $n$ lies in the bad window. As
$k+1\le 3r_j n/h_j$, success is at least
$h_j/(32 r_j n)\ge u_j/n\ge p(n)$, choosing $u_1$ sufficiently large.
This includes arbitrarily long descriptions: the applicable interval
is chosen by helper query length, not by the input arity.

\subsection{Keeping empty rows hard}
Fix $j$ and abbreviate $v=v_j$, $m=m_j$, $r=r_j$, $b=b_j$, and
$h=h_j$. With earlier tables fixed, any deterministic computation
using at most $v^j$ gates or steps and queries of length at most $v^j$
has a decision tree on $B_j$ of depth at most
\begin{equation}\label{eq:oracle-Q}
 Q_j\le \bigl(C'(m+1)^2\,2^h(v^j+1)\bigr)^{\,2+\lceil\log_2(j+1)\rceil}
       = 2^{o(v)} .
\end{equation}
Indeed each nested selector incurs the multiplicative query cost of
the lemma and a factor at most $v^j+1$ for all gates of the circuit it
simulates. Its child queries have length at most the square root of
the parent length. After at most $1+\lceil\log_2(j+1)\rceil$ such
descents all lengths are below $v$. The estimate follows from
$j\le\log_2 v$, $r=v^{1/4}$ and $h\le v^{4/5}$. This holds for every
choice of $B_j$ and every fixing of a nondeterministic computation's
guess bits.

\begin{lemma}[Empty rows against nondeterministic advice]
\label{lem:oracle-rows}
For all sufficiently large $j$, the table $B_j$ can be chosen so
that no nondeterministic oracle circuit of size at most $v_j^j$
correctly recognizes the empty rows of $B_j$ on all padded row indices
of length $v_j$. This choice works after any fixing of the earlier tables.
\end{lemma}

\begin{proof}
Use the preceding abbreviations and put $Q=Q_j$. Let
$F=(F_1,\ldots,F_m)$ be a uniform string of presence bits, and let
$W_1,\ldots,W_m$ be independent uniform $b$-bit strings, independent of
$F$. The bit at $(i,w)$ is $F_i\mathbf 1[w=W_i]$. Even an absent row
has a latent $W_i$. A correct circuit accepts row $i$ exactly when
$F_i=0$.

Fix the circuit, including its advice. Write $s_0=v^j$, and let
$d=\lceil v^{3j}\rceil$, so $d\ll m$ and $m/(d+1)$ exceeds every
fixed power of $s_0$ for large $j$. We bound its probability of being
correct on all $m$ rows.

First, except with probability at most
\begin{equation}\label{eq:oracle-many-hits}
  m\,2^{s_0}\binom{Q}{d}\,2^{-bd},
\end{equation}
every computation path on every row probes the latent address
$(i,W_i)$ of at most $d$ distinct rows. To see this, fix $F$, the
input and the guess tape. Specify the query times of the first hits of
$d$ distinct rows. Up to and including the last such time the transcript
can be reconstructed from this time list and $F$: answer zero on
unhit rows except at designated times, and use each already hit row's
recorded address thereafter. The reconstructed times specify $d$
distinct latent labels, with probability $2^{-bd}$ of all being correct;
inconsistent time lists contribute zero. Union bounding gives
\eqref{eq:oracle-many-hits}. We use the standard convention that a
size-$s_0$ circuit has at most $s_0$ useful guess bits.

Second, except with probability $\exp(-\Omega(m))$, at least $m/3$
rows are absent. For each absent row accepted by the circuit, take the
lexicographically first accepting guess tape. Conditional on $F$ and
all labels of present rows, the chosen tapes and their full expanded
query paths are fixed: none depends on the latent labels of absent rows.
Thus the probability that at least $\lceil m/12\rceil$ of these paths
probe their own absent row's latent address is at most
\begin{equation}\label{eq:oracle-self-hits}
 2^m (Q\,2^{-b})^{\lceil m/12\rceil}.
\end{equation}
This uses independence across the distinct absent labels, not across
the computations. In particular we have not chosen the advice after
conditioning on the absent labels: we union bound over fixed circuits.

Finally, fix \emph{all} latent labels $W$. Let $\mathcal G_W$ be the
set of strings $F$ on which the circuit is correct and none of the above
bad events occurs. For every $F\in\mathcal G_W$ at least $m/4$ absent
rows $i$ have an accepting path whose latent probes touch at most $d$
other rows and do not touch $i$. With $W$ fixed, the values of those
at most $d$ bits of $F$ force acceptance on input $i$, independently of
the remaining bits. This is because all other queries are either fixed
or away from a latent address. In particular, within $\mathcal G_W$ these
values force $F_i=0$.

Here is the counting argument in detail. If $\mathcal G_W$ is nonempty,
choose $F$ uniformly in it and reveal its bits in an independent random
order. Given a prefix and the next index $i$, whenever there is an
accepting computation on $i$ all of whose latent probes are to previously
revealed rows, the conditional entropy of $F_i$ is zero, by correctness
on $\mathcal G_W$. This condition is a property of the prefix: simulate every guess, halting a
path at its first request for an unrevealed presence bit. Otherwise the
conditional entropy is at most one bit. For each of the
at least $m/4$ good absent indices of the sampled $F$, its fixed
accepting path has all the required bits revealed before $i$ with
probability at least $1/(d+1)$ over the order. The entropy chain rule,
averaged over orders, therefore gives
\[
     \log_2|\mathcal G_W|\le m-\frac{m}{4(d+1)} .
\]
The same cardinality bound is trivial when the set is empty. Averaging
over $W$, the unconditional probability of success is at most
$2^{-m/(4(d+1))}$ plus the three exceptional probabilities above.

There are at most $2^{O(s_0^2)}$ circuits, including arbitrary advice,
under the charged-wire convention. All four bounds remain $o(1)$ after
a union bound over these circuits. For \eqref{eq:oracle-many-hits} use
$\log_2 Q=o(v)$ and $b=\lfloor v/2\rfloor$; for the entropy term use
$m=2^{v^{1/4}}$ and $j\le\log_2 v$. Consequently a suitable table
exists.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:oracle-bad-windows}]
Choose each successive table by Lemma~\ref{lem:oracle-rows}, taking
arbitrary values at the finitely many initial stages if necessary.
The upper endpoint $v_j^j$ of a diagonalization stage is below the
next ground length. No later choice affects computations already
diagonalized against, since the helpers use strictly shorter queries.
Define an oracle language on arbitrary strings $z$ by asking whether
the row indexed by the first $\lfloor |z|^{1/4}\rfloor$ bits is empty
in the reserved ground format of length $|z|$ (use the all-zero table
when no ground data are present, and a fixed convention for short
lengths). This language is in $\coUP^A$: its complement guesses
a column and verifies a single ground bit, and at most one column
can succeed. A polynomial-size
nondeterministic oracle circuit family deciding it would, for all
sufficiently large $j$, have size at most $v_j^j$ and would decide all
the padded row indices at length $v_j$, a contradiction. The uniform
pruner was constructed above.
\end{proof}

\subsection{The same construction can keep the entire hierarchy infinite}
\label{sec:oracle-ph}

\begin{theorem}[Infinite-hierarchy strengthening]
\label{thm:oracle-infinite-ph}
In Theorem~\ref{thm:oracle-bad-windows} the oracle may additionally be
chosen so that $\mathsf{PH}^A$ is infinite.
\end{theorem}

\begin{proof}
Use even stages of the construction for the empty-row diagonalization
in Lemma~\ref{lem:oracle-rows}. Use odd stages to diagonalize against
all clocked uniform polynomial-time alternating oracle predicates with
a fixed number $k\ge1$ of quantifier blocks starting existentially.
Assign every predicate infinitely many stages. We may skip a stage
if the estimates below do not yet apply; in particular its time, query
lengths and total number of quantified bits at length $v=v_j$ must be
bounded by $v^j$ when we act. As before all earlier tables are fixed.
The helper theorem and the uniform pruning guarantee hold for
\emph{every} choice of the table at this stage.

We use the depth hierarchy theorem in the following precise form.
For each fixed $d\ge2$ and all sufficiently large integer bottom fan-ins
$a$, there is a depth-$d$ alternating read-once monotone AND/OR tree
with bottom AND gates and common fan-in at each level, having
\[
        N=2^{(d-1)a+O_d(\log a)}
\]
leaves, which cannot be computed exactly by depth-$(d-1)$ unbounded
fan-in AND/OR circuits with input literals and size at most
$2^{N^{1/(6(d-1))}}$. This follows from the stronger average-case
lower bound of Rossman, Servedio and Tan~\cite[Theorem~1 and
Section~6, equation~(5)]{RST}, applied to their depth-regular
function $\mathrm{Sipser}_d$. Its bottom gates are AND gates of
fan-in $a$, every root-to-leaf path alternates, and its middle and top
fan-ins are $2^{a+O(\log a)}$. Their theorem allows
$d\le c\sqrt{\log N}/\log\log N$; here $d$ is fixed.
Only the worst-case consequence is needed.

Here is a uniform language for each fixed $d$. At length $v$, let
$r=\lfloor v^{1/4}\rfloor$ and parse the first $d\lfloor v/d\rfloor$
bits as $d$ integer fields of equal width
$w=\lfloor v/d\rfloor$, with remaining bits ignored. They specify positive
fan-ins $f_0,\ldots,f_{d-1}$ of product $N\le2^r$; reject invalid
encodings. Evaluate the depth-$d$ tree with these fan-ins from root to
bottom, alternating AND and OR, with AND at the bottom. Its leaves in
lexicographic order are the presence bits of the first $N$ ground rows
at length $v$. This language $L_d^A$ lies in $\mathsf{PH}^A$: quantify
one child index per level with the indicated quantifier, compute the
mixed-radix leaf index, and existentially guess the column witnessing
presence. Out-of-range children are ignored by the usual existential
or universal guards. Supplying the fan-ins in the input avoids any
uniformity requirement for generating a particular sequence of fan-ins.

For the stage assigned to $k$ blocks, take $d=k+2$ and
$a=\lfloor r/(2d)\rfloor$. For fixed $k$ and large enough $j$, the
above hard tree has $2^{\Omega_d(r)}\le N\le 2^r$, and its fan-ins
fit in the input fields. Fix the corresponding length-$v$ input $z$,
padding with zeros. We will choose the hidden labels $W_i$ of the ground
table \emph{before} choosing its presence vector $F$.

For a fixed tuple of quantified strings and the fixed input $z$,
the expanded deterministic bottom computation makes at most $Q_j$
ground queries by \eqref{eq:oracle-Q}. Let $D=\lceil v^{3j}\rceil$.
Over uniform independent labels $W_i$, the probability that
\emph{some} presence vector $F$ makes this computation probe the
latent addresses of $D$ distinct rows is at most
\[
                 \binom{Q_j}{D}2^D\,2^{-b_jD}.
\]
Indeed, record the times of the first $D$ distinct latent hits and
the $D$ presence bits of their rows in chronological order. These data
let us reconstruct the computation through the last recorded hit:
reply zero off latent addresses, and after a row has been hit, its
latent address and its presence bit are both known. The designated
hit queries therefore prescribe $D$ independent labels. This argument
avoids a union bound over the $2^{m_j}$ possible presence vectors.
The union bound over at most $2^{v^j}$ quantified tuples tends to zero,
since $\log_2 Q_j=o(v)$ and $b_j=\lfloor v/2\rfloor$.
Fix a single successful choice of $W$ simultaneously for every tuple
and every $F$.

As a function of $F$, each bottom computation now has a decision tree
of depth at most $D$: only the first probe of a row's latent address
requires reading a new bit of $F$. Compile it into a DNF or CNF of
size $O((D+1)2^D)$, choosing the top gate to agree with the innermost
quantifier. Unroll all $k$ quantifier blocks, merging that gate with
the innermost block. The resulting circuit has depth at most
$k+1=d-1$ and size $2^{O(v^j+D)}$. Fix the unused presence bits to
zero. Since $j\le\log_2 v$, we have
\[
    v^j+D = 2^{O((\log v)^2)}
       \ll 2^{\Omega_d(v^{1/4})}
       \le N^{1/(6(d-1))}
\]
with the implied positive constant chosen sufficiently small.
The depth hierarchy theorem therefore gives a choice of the first
$N$ presence bits on which the predicate disagrees with $L_d^A(z)$.
Install that table. Later stages cannot change either answer.

Consequently $L_{k+2}^A\notin\Sigma_k^{\mathsf P,A}$ for every fixed
$k\ge1$, although $L_{k+2}^A\in\mathsf{PH}^A$. The even stages still
give the nondeterministic circuit lower bound. This completes the
negative direction of Theorem~\ref{thm:main}, part~\ref{item:window}.
\end{proof}

\section{Unique isolation: when the iteration condition fails}\label{sec:detoracle}

The preceding oracle protects unsatisfiability from nondeterministic
circuits. Here the goal is different: we protect a language in
$\UP\cap\coUP$ from deterministic circuits, even though unsatisfiability may have
short advised proofs. We can therefore supply more help to the pruner.
Whenever the input has many solutions, one oracle row names a uniform
solution by its membership predicate. A deterministic observer must
query an exact address to find it. Small rows might reveal too much;
we expand them and charge their queries to shorter lengths.

\subsection{A criterion for hiding the selected point}

Let $\kappa(n)$ be an arbitrary integer in $[0,n]$, and let
\[
 M_{m,K}(t)=\min_{t< n\le m^K}\kappa(n).
\]
We impose a condition separately for each fixed circuit exponent $K\ge2$.
Set $D=1+\lceil\log K\rceil$. For an unbounded sequence of integers
$m$ there must be integer cutoffs $1\le t_0\le\cdots\le t_{D-1}$ with
\begin{equation}\label{eq:cuts}
   \sum_{i<D} t_i=o(m),\qquad
   \frac{M_{m,K}(t_j)}{\log m+\sum_{i<j}t_i}\longrightarrow\infty
     \quad(0\le j<D).
\end{equation}
The limits are along the chosen sequence, which may depend on $K$.
No algorithm is required to find cutoffs.

\begin{theorem}[Sparse solution rows]\label{thm:sparserows}
Under~\eqref{eq:cuts} there exists an oracle $O$ with a uniform
polynomial-time ordinary pruner on all satisfiable oracle circuits
of success at least
\[
  \begin{cases}
    1,&\kappa(n)=0,\\
    1/[32(\kappa(n)+1)],&\kappa(n)>0 .
  \end{cases}
\]
There is a language $\mathcal L^O\in\UP^O\cap\coUP^O$ such that for each fixed
pair of integers $K\ge2$, $c\ge1$, at all sufficiently large $m$
in the sequence for $K$, every deterministic oracle circuit of
description length at most $m^K$ has agreement less than
$1/2+m^{-c}$ with $\mathcal L^O$ under uniform $m$-bit inputs.
In particular $(\UP\cap\coUP)^O\not\subseteq\Pclass^O/\poly$.
\end{theorem}

\paragraph{Oracle definition.}

All underlying random objects in this
construction are mutually independent before their semantic oracle
values are evaluated.

For every $m\ge1$ and $x\in\bits^m$, choose a uniform word
$W_{m,x}\in\bits^m$, and let $F_m(x)$ be its first bit. The base
oracle is
\[
 O(00xy)=1
 \quad\Longleftrightarrow\quad
 |x|=|y|=m\ge1,\quad y=W_{m,x}.
\]
The two halves after the prefix have equal length. Malformed base
queries are zero. Each base row indexed by $x$ is a singleton.
The language
\begin{equation}
 {\cal L}^O=\{x:\exists y\in\bits^{|x|},\ O(00xy)=1\text{ and }y_1=1\}
 \label{eq:base-language}
\end{equation}
belongs to $\UP^O\cap\coUP^O$. Every $x$ has exactly one $y$ of its own
length with $O(00xy)=1$. Guessing $y$ and accepting when $y_1=1$ gives
exactly one accepting path on members and none on nonmembers; accepting
when $y_1=0$ does the same for the complement. The length-$m$ truth
table of ${\cal L}^O$ is the uniform $2^m$-bit string $F_m$, and these
strings are independent for distinct $m$.

For every valid oracle-circuit description $H$ of length $L$ and arity
$n\ge1$, independently choose a uniform permutation $\pi_H$ of
$\bits^n$. Set
\[
 \ell(L)=(L+4)^2,\qquad \theta(n)=2^{\kappa(n)}.
\]
For $z\in\bits^n$, the canonical helper query is
\begin{equation}
 \operatorname{key}(H,z)
 =10\,1^L0\,H\,z\,0^{\,\ell(L)-(2L+n+3)}.
 \label{eq:key}
\end{equation}
The padding length is nonnegative since $n\le L$. The parser reads $L$,
then the $L$-bit circuit description, then the $n$ bits specified by its
arity, and verifies the final padding. Alternative encodings and all
malformed helper queries are zero. Putative helper rows of arity zero
are also zero.

Write $S_H=\Sol^O(H)$. Define the helper row by
\begin{equation}
 O(\operatorname{key}(H,z))=1
 \quad\Longleftrightarrow\quad
 |S_H|\ge \theta(n)
 \ \text{and }z\text{ is the first member of }S_H\text{ in }\pi_H.
 \label{eq:helper}
\end{equation}
Thus a helper row is zero below the threshold and otherwise is the
membership predicate of one uniformly selected satisfying assignment.
A third prefix, $01$, gives deterministic control bits: for example,
$01\,1^n0\,1^i0$ gives bit $i$ of the binary expansion of $\kappa(n)$,
numbered from zero. The controls are independent of all random choices.
All remaining oracle strings are zero.

This definition is well founded. The parent $H$ queries strings of
length at most $L$, whereas its helper row has length
$(L+4)^2>L$. Define the oracle by increasing string length. Conditional
on all shorter underlying random data, $S_H$ is fixed and independent
of $\pi_H$. Hence, for every fixed address $z$,
\begin{equation}
 \Prb[O(\operatorname{key}(H,z))=1
       \mid\text{all shorter random data}]
 \le 2^{-\kappa(n)}.
 \label{eq:point-bound}
\end{equation}
This is a fixed-address bound. We do not assert that it holds after
arbitrary adaptive conditioning on negative answers.

\paragraph{Uniform pruning.}

Given $H$ with $n\ge1$ variables, read the $\lceil\log(n+1)\rceil$
control bits. If $\kappa(n)=0$, always use the helper branch, which then
isolates every nonempty set. Otherwise choose the following branches
with probability $1/2$ each.

In the helper branch, output
\[
 J(x)=H(x)\wedge O(\operatorname{key}(H,x)).
\]
The hashing branch uses the Valiant--Vazirani affine restriction~\cite{VV}. Let
\[
 B(n)=2^{\lceil\log(\kappa(n)+1)\rceil}.
\]
Choose $r$ uniformly from $\{1,\ldots,B(n)\}$, using exactly
$\log B(n)$ random bits, and choose a uniform affine map
$h:\mathbb F_2^n\to\mathbb F_2^r$. Output
\[
 J(x)=H(x)\wedge[h(x)=0^r].
\]
Both branches prune on every random tape. The helper key has length
$O(L^2)$ and can be wired explicitly using the constant description
of $H$ and the current input $x$. Since
\[
 B(n)<2(\kappa(n)+1)\le2(n+1),
\]
the affine map, its random tape, and its evaluation circuit also have
polynomial size. Thus the construction has worst-case polynomial running
time and bounded polynomial randomness. At arity zero, return $H$.

Let $A=|\Sol^O(H)|>0$. If $A\ge \theta(n)$, the helper branch always
isolates. Otherwise
\[
 r_*=\lceil\log A\rceil+1\le\kappa(n)+1\le B(n)
\]
is an available hashing scale. At distinct inputs, a uniform affine
map has independent uniform values. With
$\lambda=A2^{-r_*}\in[1/4,1/2]$, summing over the possible unique
survivor and union-bounding its competitors gives
\begin{align*}
 \Prb[|\{x\in\Sol^O(H):h(x)=0^{r_*}\}|=1]
 &\ge A2^{-r_*}-A(A-1)2^{-2r_*}\\
 &\ge\lambda(1-\lambda)\ge1/8.
\end{align*}
The branch and scale choices therefore give success at least
$1/[16B(n)]\ge1/[32(\kappa(n)+1)]$. This proves the isolation guarantee
for every outcome of the oracle construction.

\subsection{Expanding short rows without conditioning on their answers}

Fix integers $K\ge2$ and $c\ge1$, and a sufficiently large length
$m$ in the sequence for $K$. Put
\[
 N=2^m,\qquad s=m^K,\qquad b=2m+2.
\]
We bound the probability that a fixed oracle circuit $C$ of description
length at most $s$ agrees with $F_m$ on at least a $1/2+m^{-c}$ fraction of the $N$ inputs.

With $D=1+\lceil\log K\rceil$ put
\[
 U_j=m^{K/2^j}\qquad(0\le j\le D).
\]
For large $m$, $U_D<b$. Each helper row with canonical query length
in $[b,s]$ belongs to a band
\[
 U_{j+1}<\ell\le U_j,\qquad 0\le j<D,
\]
intersected with $[b,s]$. Its parent description has length
$L<\sqrt{\ell}\le U_{j+1}$, so every semantic child query is in a later
band or below $b$.

Choose the cutoffs $t_0,\ldots,t_{D-1}$ from~\eqref{eq:cuts}. A helper
row in band $j$ is small if its arity is at most $t_j$, and large
otherwise. This classification is a property of the row, independent
of the path by which a circuit reaches it.

Let $Z$ consist of all base random objects at lengths other than $m$,
and all helper permutation seeds except those of large rows in these
bands. In particular, $Z$ determines the entire oracle prefix below
query length $b$. The target witnesses $W_{m,x}$ and the remaining
large-row seeds are mutually independent and independent of $Z$. In
particular the truth table $F_m$ of first bits is a uniform string
independent of $Z$.

The variable $Z$ is mathematical side information, not circuit advice.
It fixes the seeds of small rows, not their oracle answers. Such
answers can depend on the target base block and must be recomputed
through the exact simulation below.

\paragraph{Exact expansion.}

Condition on $Z$ and evaluate $C$ on every $m$-bit input in a fixed
order. Use the following exact mathematical simulation for oracle
calls:
\begin{enumerate}
\item Control queries, queries below $b$, malformed queries, and base queries outside
the target block are answered from $Z$.
\item For a small helper row, enumerate all assignments of its parent,
recursively evaluate that parent on each assignment, and use its fixed
permutation seed to determine the requested helper answer.
\item Target base queries and large helper queries are primitive queries.
\end{enumerate}
This simulation need not be efficient; its role is to count information.

Use one global cache across all input evaluations and recursive calls.
After a primitive query to a helper row first returns one, that entire
singleton row is known: the queried address is one and all other
addresses are zero. Subsequent queries to that row are answered from
the cache. Apply the same rule to each target base row indexed by $x$.
Every primitive positive therefore belongs to a distinct row.

Each small row in band $i$ has at most $2^{t_i}$ assignments and a
parent with at most $s$ gates. Each recursive expansion moves to a
later band. The following deterministic upper bounds, rounded upward
where necessary, suffice:
\begin{align}
 Q_0&=Ns,\label{eq:Q0}\\
 Q_j&=N s^{D+1}2^{\sum_{i<j}t_i}
             &&(1\le j<D),\label{eq:Qj}\\
 Q_B&=N s^{D+1}2^{\sum_{i<D}t_i}.
             \label{eq:QB}
\end{align}
Here $Q_j$ bounds primitive queries in helper band $j$, and $Q_B$
bounds primitive queries in the target base block. A path expands
at most one small row per band; multiplying its gate and assignment
branching bounds proves these estimates. They also cover direct calls
and paths that skip bands. Caching can only decrease the counts.

By \eqref{eq:cuts},
\begin{equation}
 Q_{\rm tot}=Q_B+\sum_{j<D}Q_j=N\exp(o(m)),
 \qquad \log Q_{\rm tot}=O(m).
 \label{eq:Q-total}
\end{equation}
All asymptotic constants here may depend on the fixed $K$, $D$, and
threshold function.

\subsection{The information in a complete transcript}

Maintain separate primitive-query counters for each helper band and
for the target base block. Encode a complete transcript by the indices
at which these counters receive positive answers. Given $C$, $Z$, and
these lists, the simulator answers one exactly at listed indices and
zero elsewhere. It performs its small-row expansions and cache rules
deterministically. Thus the lists determine every queried address and
the complete output truth table. Inconsistent lists can be discarded.

Put
\[
 p_j=2^{-M_{m,K}(t_j)}\quad(0\le j<D),\qquad p_B=2^{1-m}.
\]

\begin{lemma}[Fixed complete transcripts]\label{lem:transcript}
Conditional on $Z$ and, optionally, on any fixed value $F_m=\alpha$,
a fixed complete transcript having $k_j$ primitive positives in
helper band $j$ and $k_B$ primitive positives in the base block
has probability at most
\[
 \prod_{j<D}p_j^{k_j}\,p_B^{k_B}.
\]
\end{lemma}
\begin{proof}
The positive-index lists fix all query addresses. Discard every
negative-answer constraint and all other consistency requirements.
By the global cache rule, positive helper constraints concern
distinct helper rows, and positive base constraints concern distinct
target indices $x$.

Integrate the seeds of the positively constrained large helper rows
in decreasing canonical row length. Conditional on all shorter
random data, the parent solution set of such a row is fixed and
independent of its own permutation. If active, the row chooses
uniformly from at least $2^{\kappa(n)}$ satisfying points; otherwise
its positive constraint is impossible. A large row in band $j$
has $t_j<n\le m^K$, so its one fixed positive address costs probability
at most $2^{-\kappa(n)}\le p_j$.

Constraints on shorter rows cannot depend on this longer seed.
Rows of equal canonical length cannot query one another. Therefore
decreasing-length integration removes these constraints one at a time
and gives the product of the helper factors. Crucially, this argument
does not condition successively on the negative answers of an
adaptive execution. It bounds fixed positive constraints after
discarding those negative constraints.

After removing all helper constraints, a positive base constraint at
$x$ requires its independent witness $W_{m,x}$ to equal one fixed
address. Conditional on any $F_m=\alpha$, the witness $W_{m,x}$ is
uniform over the $2^{m-1}$ words with first bit $\alpha(x)$, so this
costs at most $2^{1-m}$, independently for distinct $x$. Integrating
these witnesses gives the base factor.
\end{proof}

\paragraph{Counting sparse transcripts.}

Let
\[
 \mu=Q_Bp_B+\sum_{j<D}Q_jp_j.
\]
Condition~\eqref{eq:cuts} gives
\begin{equation}
 \mu=N\,m^{-\omega(1)}.
 \label{eq:mu}
\end{equation}
Indeed, for each helper band $j$, $M_{m,K}(t_j)$ dominates
$\sum_{i<j}t_i$ and every constant multiple of $\log m$ by
\eqref{eq:cuts}. Thus
$Q_jp_j/N=m^{-\omega(1)}$. The base term is
$Q_Bp_B=\exp(o(m))$, which is smaller than $N/m^A$ for every
fixed $A$ and sufficiently large $m$.

Set $R=\lfloor N/m^{2c+3}\rfloor$. For every real $z>1$, counting
positive-index lists and applying Lemma~\ref{lem:transcript} gives,
uniformly in $Z$ and $\alpha$,
\begin{align}
 \Prb[\text{at least }R\text{ primitive positives}\mid Z,F_m=\alpha]
 &\le z^{-R}(1+zp_B)^{Q_B}
              \prod_{j<D}(1+zp_j)^{Q_j}\notag\\
 &\le\exp(-R\ln z+z\mu).
 \label{eq:tail}
\end{align}
The binomial coefficients implicit in the first line count lists;
this is not an independence assertion about primitive answers.
Taking $z=e$ and using $\mu=o(R)$ yields
\begin{equation}
 \Prb[\text{at least }R\text{ primitive positives}\mid Z,F_m=\alpha]
 \le e^{-R/2}
 \label{eq:tail-simple}
\end{equation}
for all sufficiently large $m$.

There are at most
\begin{equation}
 \sum_{r<R}\binom{Q_{\rm tot}}r=2^{o(N/m^{2c})}
 \label{eq:few-lists}
\end{equation}
tuples of positive-index lists with fewer than $R$ positives.
Combining the separate-band counts gives this binomial bound by
convolution. Its logarithm is at most
$O(R\log Q_{\rm tot})=O(N/m^{2c+2})=o(N/m^{2c})$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:sparserows}]
Conditional on $Z$, each list tuple determines just one output truth
table, whereas $F_m$ is still a uniform $N$-bit string. The event
that a given tuple occurs and its output table has agreement at least
$1/2+m^{-c}$ is contained in the event that this one fixed table
has such agreement. The latter has probability at most
$\exp(-2N/m^{2c})$ by Hoeffding's inequality. We have not conditioned
on the tuple occurring. Taking a union bound over the sparse tuples
and adding~\eqref{eq:tail-simple} bounds the probability of high
agreement for a fixed circuit by
\[
          e^{-R/2}+\exp\bigl(-2N/m^{2c}+o(N/m^{2c})\bigr).
\]
There are fewer than $2^{m^K+1}$ circuit descriptions including all
hardwired advice. Even after this union bound the probability is
summable over $m$ in the sequence for $K$. By the first
Borel--Cantelli lemma only finitely many such lengths fail, almost
surely. Intersect over the countably many choices of $K,c$.
The language in~\eqref{eq:base-language} and its complement are
unambiguous on every input, and the pruning guarantee holds for every outcome of the random choices.
Polynomial description length and polynomial circuit size are
equivalent here, completing the proof.
\end{proof}

\subsection{From a failed iteration to hard lengths}\label{sec:failed}

\begin{proof}[Negative direction of Theorem~\ref{thm:main}, part~\ref{item:iterate}]
Suppose $\crit(p)$ fails. Define the global threshold
\[
          \kappa(n)=\min\{n,\lfloor f(n)/128\rfloor\}.
\]
If it is zero the helper isolates perfectly. Otherwise $f(n)\ge128$
and $32(\kappa(n)+1)\le f(n)-1$, so the success guaranteed by
Theorem~\ref{thm:sparserows} is at least $p(n)$, including at
small arities. We verify~\eqref{eq:cuts} without assuming that $f$
is nondecreasing.

Fix $K$ and its $D=1+\lceil\log K\rceil$. By failure
of~\eqref{eq:iter}, arbitrarily large $x$ satisfy
\[
            F^{\circ 2D}(x)>\log x,\qquad F=F_{x,2K}.
\]
Put $m=x^2$, so that the upper end of this suffix minimum is exactly
$m^K$. Since $F(x)\le f(x)\le x$ for large $x$, the iterates from $x$
are nonincreasing by monotonicity of $F$. All the first $2D$ values
therefore exceed $\log x$. For integer $y$ in the budget let
\[
       g(y)=\max\{1,\lfloor\sqrt{\lfloor F(y)/128\rfloor}\rfloor\}.
\]
This map is nondecreasing. Whenever $a=F(y)$ is sufficiently large,
$F(F(y))\le f(a)=a^{o(1)}\le g(y)$. The estimate is uniform in the
choice of $x$. By induction $g^{\circ i}(x)\ge F^{\circ 2i}(x)$ for
$0\le i\le D$. Also $g(x)\le x$, so these iterates are nonincreasing.

Take $t_{D-1}=x$ and $t_{i-1}=g(t_i)$ for $1\le i<D$.
Their sum is at most $Dx=o(m)$, and all are larger than $\log x$.
For every $t_i<n\le m^K$, we have $f(n)\ge F(t_i)$, and the cap
in $\kappa(n)$ is inactive since $n$ tends uniformly to infinity.
Thus
\[
  M_{m,K}(t_0)\ge g(t_0)^2>(\log x)^2,\qquad
  M_{m,K}(t_i)\ge t_{i-1}^2\quad(1\le i<D).
\]
The first bound dominates $\log m=2\log x$, and the remaining
denominators in~\eqref{eq:cuts} are at most $(D+2)t_{i-1}$.
This proves the cutoff condition for each $K$, with a single global
$\kappa$. Theorem~\ref{thm:sparserows} now gives the claimed oracle.
\end{proof}

The proof explains the square-root slack on both sides of the
iteration criterion. Two steps of the positive recursion absorb
a square in the new width. In the converse, two iterations of $F$
fit below the square root of a threshold. Both comparisons use
$f(a)=a^{o(1)}$. They need not hold for a general polynomially
growing reciprocal.

\subsection{A hierarchy of success rates}\label{sec:hierarchy}

We give an explicit family of examples. The same oracle can in fact
support the whole family. Let $\tower_0(x)=x$,
$\tower_{i+1}(x)=2^{\tower_i(x)}$, and write $\Lop_i$ for $i$ iterated
logarithms, with $\Lop_0(x)=x$. Define integer functions
\[
 \widehat\Lop_0(n)=n+16,\qquad
 \widehat\Lop_{i+1}(n)=
       \big\lceil\log\max\{4,\widehat\Lop_i(n)\}\big\rceil,\qquad
 \kappa_k(n)=\min\{n,\tower_k(\lceil\sqrt{\widehat\Lop_k(n)}\rceil)\}.
\]
For fixed $k\ge1$ these are nondecreasing, polynomial-time computable
by saturating the exponentials at $n$, and satisfy
$\Lop_k\kappa_k(n)=\sqrt{\Lop_k n}+O(1)$.
In particular $\kappa_k=n^{o(1)}$ and
$\kappa_{k+1}=o(\kappa_k)$: writing $z=\Lop_{k+1}n$, the arguments
to the outer $k$ exponentials are $2^{z/2}+O(1)$ and
$2^{\sqrt z+O(1)}$, respectively.
For every fixed $k$ and $A>0$,
$\kappa_k(n)/(\log n)^A\to\infty$.
For $k=1$ this follows by taking logs; for $k\ge2$ compare
$\tower_{k-1}(\sqrt u+O(1))$ with $A\tower_{k-2}(u)$,
where $u=\Lop_k n$. For each fixed $J$,
$\Lop_k(\kappa_k^{\circ J}(n))\ge(\Lop_k n)^{1/2^J}$
eventually, exceeding $\Lop_k(\log n)=\log(\Lop_k n)$.
Thus each rate $1/\kappa_k$ separately fails the deterministic
criterion.

\begin{corollary}[One oracle for all fixed heights]\label{cor:heights}
There exists a single oracle $O$ with
$\coNP^O\subseteq\NP^O/\poly$ and
$(\UP\cap\coUP)^O\not\subseteq\Pclass^O/\poly$
and a single uniform pruner working on all satisfiable inputs with
success at least $1/\kappa_k(n)$ eventually for each fixed $k$.
The language in $\UP^O\cap\coUP^O$ can have agreement below $1/2+m^{-c}$
against all circuits of description length at most $m^K$ for all
sufficiently large $m$, for each fixed $K,c$.
\end{corollary}

\begin{proof}
Put $H(n)=\max(\{0\}\cup\{j\ge1:\tower_j(2^j)\le n\})$ and set
\[
 b(n)=\min\bigl(\{n\}\cup\{\kappa_i(n):1\le i\le H(n)\}\bigr),
 \qquad \kappa(n)=\max_{a\le n} b(a).
\]
The maximum makes $\kappa$ nondecreasing and $\kappa(n)\le n$.
For every fixed $k$, eventually $b(n)\le\kappa_{k+1}(n)$.
The prefix maximum preserves $\kappa(n)=o(\kappa_k(n))$, since
$\kappa_{k+1}$ is nondecreasing and $\kappa_k$ diverges.

We verify~\eqref{eq:cuts} on all large lengths. For $H=H(m)$ let
$r=\Lop_{H+1}m\ge H$, $a_j=3^{j+1}$ and
$t_j=\lceil\tower_H(r^{a_j})\rceil$. Here $H\to\infty$ and
$\log m=\tower_H(r)$. For each fixed $a>0$ and all large $r$,
\[
  \frac{\tower_{H-1}(r^a)}{\tower_{H-1}(2^r)}
       \le \frac{r^a}{2^r}\longrightarrow0,
\]
since exponentiation increases the ratio of the larger to the smaller
argument for arguments at least two. Hence $\log t_j=o(\log m)$,
so $t_j=m^{o(1)}$ and $H(t_j)\le H$.
For $y=t_j$ we have $\Lop_H y\ge r^{a_j}$. For every $1\le i\le H$,
\[
 \tower_{i-1}(\sqrt{\Lop_{i-1}y})
       \ge \tower_i(\sqrt{\Lop_i y}),
\]
because $2^{z/2}\ge 2^{\sqrt z}$ for $z=\Lop_i y\ge4$.
Rounded logarithms only increase the arguments. The cap at $y$
is also no smaller than the final expression. Thus
\[
       \kappa(t_j)\ge b(t_j)\ge\tower_H(r^{a_j/2}).
\]
For $j=0$ this dominates $\log m$ by a diverging factor.
For $j>0$, $a_j/2>a_{j-1}$ gives the same domination of $t_{j-1}$.
The monotonicity of $\kappa$ proves~\eqref{eq:cuts}.
Apply Theorem~\ref{thm:sparserows} and use
$32(\kappa(n)+1)\le\kappa_k(n)$ eventually for each fixed $k$.
The positive inclusion follows from Theorem~\ref{thm:main} since
already $\kappa_1(n)=n^{o(1)}$.
\end{proof}

\section{Odd isolation: an exact relativized dichotomy}
\label{sec:oracle-barrier}

We first prove the negligible-excess separation, then extend it to an exact classification of arbitrary excess functions in Theorem~\ref{thm:irregular-dichotomy}. The construction supplies the full code of a uniform pruner and its explicit output circuits, so it covers transformations that inspect circuit descriptions and query the common oracle directly.

\begin{theorem}[Negligible-excess oracle separation]
\label{thm:negligible-oracle}
Let $\gamma:\mathbb N_{\ge1}\to[0,1/16]$ satisfy
\[
 \text{for every fixed }c>0,\qquad
 \gamma(n)=o(n^{-c}).
\]
There exist an oracle $A$ and a uniform randomized polynomial-time transformation $I$ such that:
\begin{enumerate}
\item For every oracle circuit $H$ on $n\ge1$ variables and every random tape,
      $I(H;\rho)$ is an oracle circuit on the same variables and
      $\Sol^A(I(H;\rho))\subseteq\Sol^A(H)$.
\item For every satisfiable such $H$, uniformly over its description length,
      \[
       \Pr_\rho[\,|\Sol^A(I(H;\rho))|\text{ is odd}\,]
       \ge \frac12+\gamma(n).
      \]
\item $\mathsf{UP}^A\not\subseteq\mathsf{P}^A/\mathsf{poly}$, and hence
      $\mathsf{NP}^A\not\subseteq\mathsf{P}^A/\mathsf{poly}$.
\end{enumerate}
The oracle may depend on $\gamma$. No computability or monotonicity assumption on $\gamma$ is needed.
\end{theorem}

For example, the theorem applies to
$\gamma(n)=2^{-(\log(n+2))^2-10}$ and to the substantially larger
$\gamma(n)=(n+2)^{-(\log\log(n+4))^2}/16$.
More generally it applies to every superpolynomially small excess, however slowly its polynomial exponent tends to infinity.

\subsection{Encoding and the random oracle}

Fix a conventional explicit encoding of Boolean oracle circuits in which description length $h$ bounds the number of gates, the declared number $n$ of inputs, and the length of every oracle query. Oracle input wires are included in the encoding. This convention is polynomially equivalent to the usual circuit-size convention.
Use two disjoint query types, with all malformed queries answered by zero.

\paragraph{Base queries.}
For every $m\ge1$ and $x\in\{0,1\}^m$, choose independently
\[
 b_x\sim\operatorname{Bernoulli}(1/2),
 \qquad w_x\sim\operatorname{Unif}(\{0,1\}^m).
\]
The base part of the oracle is
\[
 B(x,w)=b_x\,\boldsymbol 1[w=w_x].
\]
Encode $(x,w)$ with a type prefix and a length delimiter, using $O(m)$ bits.
The language
\begin{equation}
 L^A=\{x:\exists w\in\{0,1\}^{|x|}\ B(x,w)=1\}
 \label{eq:oracle-language}
\end{equation}
belongs to $\mathsf{UP}^A\subseteq\mathsf{NP}^A$, since there is at most one accepting witness $w$, and its characteristic bit on $x$ is $b_x$.

\paragraph{Mask queries.}
For every valid oracle circuit description $H$ of length $h$, on $n\ge1$ variables, and every seed
$r\in\{0,1\}^{a(h)}$, where
\[
 a(h)=4h+32,
 \qquad \ell(h)=16(h+1)^4,
\]
include a row of queries $R(H,r,x)$ indexed by $x\in\{0,1\}^n$.
Each query has length exactly $\ell(h)$, using a canonical padded encoding of $(H,r,x)$.
For instance, a type prefix, a unary delimiter for $h$, and the three payloads fit within this length. The arity $n$ is read from $H$ and the remaining padding must be zero.
Every query made by $H$ has length at most $h<\ell(h)$.

Independently choose, for every row $(H,r)$, a uniform raw truth table
$U_{H,r}:\{0,1\}^n\to\{0,1\}$ and a bit $K_{H,r}$ with
\begin{equation}
 \Pr[K_{H,r}=1]=\frac12+\beta_n,
 \qquad \beta_n=2\gamma(n)+2^{-n-5}.
 \label{eq:oracle-bias}
\end{equation}
The raw tables, parity bits, and base blocks are mutually independent.
They are construction randomness; only $B$ and the resulting $R$ entries are accessible through $A$.
In particular, there is no oracle query revealing a raw table or a parity bit.

Define the actual mask rows in increasing query length.
Let $S_H=\Sol^A(H)$, which is already determined by shorter oracle queries.
If $S_H=\varnothing$, put $R(H,r,x)=U_{H,r}(x)$.
Otherwise let $z_H$ be its lexicographically first point and put
\begin{equation}
 R(H,r,x)=U_{H,r}(x)\oplus
 \boldsymbol 1[x=z_H]\left(
       \bigoplus_{y\in S_H}U_{H,r}(y)\oplus K_{H,r}
                         \right).
 \label{eq:oracle-row}
\end{equation}
This defines a single, consistent infinite oracle: every dependency of a row is on strictly shorter query strings. When $S_H\ne\varnothing$,
\begin{equation}
 \bigoplus_{x\in S_H}R(H,r,x)=K_{H,r}.
 \label{eq:oracle-row-parity}
\end{equation}

\subsection{A simultaneous guarantee for every circuit}

The transformation $I$ chooses a uniform seed $r$ and outputs
\begin{equation}
 I(H;r)(x)=H(x)\wedge R(H,r,x).
 \label{eq:oracle-pruner}
\end{equation}
The description of $H$ is hardwired into the new oracle query, while its $n$ assignment bits are supplied by the inputs.
The output size and construction time are polynomial in $h$, and the random tape has length $4h+32$. The transformation does not need to compute $\gamma$.
Pruning holds for every tape.

Let $G_H$ be the event that at least a $1/2+\gamma(n)$ fraction of the $2^{a(h)}$ bits $K_{H,r}$ equal one. Hoeffding's inequality and
$\beta_n-\gamma(n)\ge2^{-n-5}$ give
\begin{equation}
 \Pr[\neg G_H]
 \le \exp\!\left(-2\,2^{4h+32}(\beta_n-\gamma(n))^2\right)
 \le \exp(-2^{2h+23}),
 \label{eq:oracle-good-row}
\end{equation}
using $n\le h$.
There are at most $2^h$ descriptions of length $h$, so
\begin{equation}
 \Pr[G]\ge1-\sum_{h\ge1}2^h\exp(-2^{2h+23})>0.99,
 \qquad G:=\bigcap_H G_H.
 \label{eq:oracle-good-all}
\end{equation}
By \eqref{eq:oracle-row-parity}, $G$ implies the desired odd-pruning guarantee simultaneously for all satisfiable oracle circuits. The event $G_H$ was imposed also for unsatisfiable circuits; this is harmless and avoids any conditioning on satisfiability in the concentration argument.
The extra $2^{-n-5}$ in \eqref{eq:oracle-bias} ensures concentration even if the target excess is smaller than $2^{-\operatorname{poly}(n)}$.

\subsection{A counting lemma for hidden witnesses}

\begin{lemma}[Predicting independent hidden-witness labels]
\label{lem:needle-labels}
Consider $J$ independent blocks, each empty with probability $1/2$ and otherwise containing one uniformly chosen element of an $N$-point universe.
Let a deterministic adaptive algorithm make at most $b<N/2$ membership queries and then predict all $J$ nonemptiness labels.
It may use arbitrary fixed auxiliary information independent of the blocks.
Its probability of predicting every label correctly is at most
\begin{equation}
 2^{-J}\exp(2b/N).
 \label{eq:needle-count}
\end{equation}
\end{lemma}
\begin{proof}
Repeated queries can be removed.
Fix a complete transcript and let $Z$ be the number of blocks in which the algorithm found a positive element.
For an unhit block with $b_i$ negative probes, the conditional probability of emptiness is
\[
 \frac{1/2}{(1/2)+(1/2)(1-b_i/N)}
   =\frac1{2-b_i/N}.
\]
This is the larger of its two label probabilities.
For a fixed transcript, the consistency constraints factor over the blocks, even though the query schedule was adaptive: the schedule is determined by the fixed preceding answers.
The posterior distributions of the blocks therefore remain independent.
Since $b_i/N<1/2$ and $(1-t/2)^{-1}\le e^t$ for $0\le t\le1/2$, the conditional probability of any proposed label vector is at most
\[
 \prod_{\text{unhit }i}\frac1{2-b_i/N}
 \le 2^{-J}2^Z\exp(b/N).
\]
Before a positive element has been found in a block, a fresh query there is positive with conditional probability
$1/(2N-b_i)\le1/N$.
Thus, after padding the query schedule to length $b$ if necessary,
\[
 \mathbb E[2^Z]\le(1+1/N)^b\le e^{b/N}.
\]
Averaging the preceding conditional bound proves \eqref{eq:needle-count}.
\end{proof}

\subsection{A reference distribution with hard nonemptiness labels}

Write $\mathbb P$ for the distribution of $A$ just constructed.
Fix an integer $k\ge1$ and an input length $m$, and set
\[
 M=m^k,\qquad T=\lfloor\sqrt m\rfloor,\qquad J=m^{k+2}.
\]
For sufficiently large $m$, choose $J$ distinct designated strings in $\{0,1\}^m$, for example the lexicographically first ones.
Let $E_{m,k}$ be the event that some oracle circuit of description length at most $M$ correctly decides $L^A$ on all these $J$ strings.

Define a reference oracle distribution $\mathbb Q_m$ by replacing every parity bit in a row of arity $n>T$ by a fair bit. All other independent construction variables retain their original laws, and the row rule \eqref{eq:oracle-row} is unchanged.

A row with a fair parity bit is a uniform entire truth table, independent of all shorter oracle information. Indeed, for any fixed nonempty set $S$, a uniform raw table corrected at one fixed point of $S$ to have an independent fair parity is again uniform; for empty $S$ this is immediate.
Consequently $\mathbb Q_m$ has an equivalent generation procedure:
generate all rows of arity $n>T$ as independent uniform truth tables $V_{H,r}$; retain the original raw tables and parity bits for the smaller-arity rows; then compute only the latter by the recursive rule.
The base blocks, the $V$ tables, and the small-row raw randomness are independent in this representation.
For the joint-independence assertion, condition on all base blocks and all small-row primitive data and proceed in increasing query length. Every earlier small-row value is determined by these fixed data and earlier large-row values. A fresh large row is uniform conditional on all those values; rows of the same query length do not depend on each other. Induction gives the claimed product law.

Fix all this auxiliary information and all base blocks except the $J$ designated blocks.
To evaluate an oracle circuit under $\mathbb Q_m$, answer large-arity row queries directly from the fixed $V$ tables.
For a row of arity at most $T$, enumerate its at most $2^T$ assignments, evaluate $H$ on each, and apply \eqref{eq:oracle-row}.
Every recursive row dependency decreases query length from $\ell(h)$ to at most $h\le\ell(h)^{1/4}$.
Starting with a circuit of description length $M$, there are $O(\log\log M)$ recursive levels.
A crude upper bound on the total number of base queries needed to evaluate the circuit on all designated inputs is
\begin{equation}
 b\le JM(CM2^T)^{C(1+\log\log(M+2))}
   =2^{O_k(\sqrt m\log\log(m+2))}=2^{o(m)}
 \label{eq:oracle-reference-queries}
\end{equation}
for an absolute constant $C$. Computational time and the size of the fixed auxiliary tables are immaterial to this membership-query bound.
Queries outside the designated blocks have fixed answers.

For large $m$, $b<2^m/2$.
Lemma~\ref{lem:needle-labels}, with $N=2^m$, bounds the success probability of any one circuit by $2^{-J}\exp(2b/2^m)$.
There are fewer than $2^{M+1}$ circuit descriptions of length at most $M$.
A union bound, followed by averaging the auxiliary information, gives
\begin{equation}
 \mathbb Q_m(E_{m,k})
 \le 2^{M+1-J}\exp(2b/2^m)
 \le \exp(-cJ)
 \label{eq:oracle-reference-hard}
\end{equation}
for an absolute $c>0$ and sufficiently large $m$ depending on $k$.

\subsection{The global success event has constant effective depth}

For the distribution comparison we return to the original raw-table representation of both $\mathbb P$ and $\mathbb Q_m$.
Fix every base block, every raw table $U$, and every parity bit belonging to a row of arity at most $T$.
Call these fixed data the environment.
Their joint law is identical under the two distributions.
Only the independent parity bits of rows with arity $n>T$ remain as variables.

It is important that this is a different representation from the independent-$V$ representation used for query counting.
Both represent the same reference law, but the $U$ tables and the $V$ tables must not be identified pointwise.

\begin{lemma}[Constant-depth representation of the global event]
\label{lem:oracle-event-depth}
For each fixed $k$, and every fixed environment, $E_{m,k}$ is computed by an unbounded-fanin AND/OR/XOR/NOT circuit in the remaining parity bits, of depth $d_k=O(1+\log(k+2))$ and size
$\exp(m^{O_k(1)})$.
The bounds are uniform over the environment.
\end{lemma}
\begin{proof}
First consider a fixed circuit $H$ of description length $h$ and a fixed assignment $y$.
Unroll its evaluation by branching on its successive oracle answers.
There are at most $2^h$ transcripts.
Along a fixed transcript, every oracle query address is a fixed string of length at most $h$.
The output is therefore a depth-two DNF of size $2^{O(h)}$ over oracle-answer literals at fixed addresses.
This deals explicitly with oracle gates whose addresses depend on earlier oracle answers.

For a row query $R(H,r,x)$, write $H(y)$ for these output expressions.
Its first-satisfying-point indicator is
\[
 H(x)\wedge\bigwedge_{y<x}\neg H(y),
\]
and its raw parity is
\[
 \bigoplus_{y\in\{0,1\}^n}
       \bigl(H(y)\wedge U_{H,r}(y)\bigr).
\]
Together with \eqref{eq:oracle-row}, these give a constant-depth AND/OR/XOR/NOT circuit of size $2^{O(h)}$ over its own parity bit and oracle entries of lengths at most $h$.
Raw-table bits are constants.

Every oracle entry of total query length less than $\ell(T+1)$ is constant in the remaining parity-bit variables.
For a mask entry at such a length, its source description has length $h\le T$, hence arity at most $T$; all its descendants have still shorter query lengths.
Induction on length proves the claim.
Base entries and malformed entries are already constants.
We do not assert that every small-arity row is constant: a small-arity row with a long description can depend on large-arity rows.

Thus the recursive expansion can stop below
$\ell(T+1)=\Theta(m^2)$.
Beginning at query length at most $M=m^k$, each row expansion takes fourth roots of the maximum descendant length.
Only $O(1+\log(k+2))$ expansions are needed to reach the cutoff.
Each adds constant depth.
Even without sharing subcircuits, the resulting size is bounded by
$\exp(m^{O_k(1)})$.

Finally, for each candidate description, AND together the correctness conditions on the $J$ designated inputs, comparing with their now-fixed labels $b_x$.
OR these conditions over all fewer than $2^{M+1}$ descriptions.
These two layers preserve the asserted depth and size bounds.
\end{proof}

The use of the \emph{global} event $E_{m,k}$ is essential here.
We compare its two probabilities directly; we do not incur an additive comparison error separately for each of exponentially many candidate circuits.
The circuit inputs are genuinely independent latent parity bits.
No inference from approximate low-order independence of the final oracle entries is involved.

\subsection{Coin indistinguishability}

The comparison step needs two facts about polynomials over a prime field
$\F_p$. We state them for every fixed prime $p$; this section uses only
$p=2$.

The first is the field-general coin bound of Srinivasan
\cite[Definition~4.1, equation~(13), and Theorem~4.2]{SrinivasanHegedus}.
For a fixed prime $p$, any $N\ge1$, and parameters $\delta,\varepsilon$
tending to zero, a polynomial over $\F_p$ that distinguishes
$\operatorname{Bernoulli}(1/2-\delta)^{\otimes N}$ from
$\operatorname{Bernoulli}(1/2)^{\otimes N}$ with error at most
$\varepsilon$ on each distribution has degree
$\Omega_p(\delta^{-1}\log(1/\varepsilon))$, with a constant independent
of $N$. We apply it only to polynomials that are Boolean-valued on
Boolean inputs, so the acceptance convention is unambiguous. For $p=2$
the constant-error case is also \cite[Theorem~21]{LSSTV}. The following
lemma records the version with auxiliary randomness, constant error, and
means $1/2$ and $1/2+\delta$.

\begin{lemma}[Coin degree with auxiliary randomness]\label{lem:coin-mixture}
Fix a prime $p$. There is $c_p>0$ such that the following holds for all
sufficiently small $\delta>0$ and every $N\ge1$. Let $\mathcal P$ be any
distribution over polynomials in $\F_p[X_1,\ldots,X_N]$ of degree at most
$D$, sampled independently of the input, and write
\[
 \mu_0=\operatorname{Bernoulli}(1/2)^{\otimes N},\qquad
 \mu_\delta=\operatorname{Bernoulli}(1/2+\delta)^{\otimes N}.
\]
If
\[
 \Pr_{P\sim\mathcal P,\,X\sim\mu_0}[P(X)=1]\le\tfrac1{10},
 \qquad
 \Pr_{P\sim\mathcal P,\,X\sim\mu_\delta}[P(X)=1]\ge\tfrac9{10},
\]
or the same holds with $\mu_0$ and $\mu_\delta$ exchanged, then
$D\ge c_p/\delta$.
\end{lemma}
\begin{proof}
For each polynomial $P$ put $B_P=1-(P-1)^{p-1}$. By Fermat's little
theorem this is the indicator of $P=1$, so it is Boolean-valued, has
degree at most $(p-1)D$, and has the same acceptance probabilities as $P$.
If the roles of $\mu_0$ and $\mu_\delta$ are exchanged, replace $B_P$ by
$1-B_P$.

Let $e_0(P)=\Pr_{\mu_0}[B_P=1]$ and $e_\delta(P)=\Pr_{\mu_\delta}[B_P=0]$.
Their expected sum is at most $1/5$, so some fixed $B=B_P$ in the support
has $e_0(B)+e_\delta(B)\le1/5$. Evaluate $B$ on an odd number
$T=O(\log(1/\delta))$ of disjoint blocks of $N$ input coins and take the
majority. By a Chernoff bound, for a large enough absolute constant in
$T$, both errors become at most $\delta$. Every Boolean function on $T$
bits has an exact multilinear polynomial over $\F_p$ of degree at most
$T$, so the composed polynomial is Boolean-valued and has degree at most
$(p-1)TD$. Substituting $1-X_i$ for every input variable turns means
$1/2+\delta$ and $1/2$ into $1/2-\delta$ and $1/2$, and complementing the
output if necessary matches the acceptance direction of Srinivasan's
convention; neither step changes the degree. Srinivasan's theorem with $\varepsilon=\delta$ now gives
$(p-1)TD=\Omega_p(\delta^{-1}\log(1/\delta))$, hence
$D=\Omega_p(1/\delta)$.
\end{proof}

The second fact is the standard upper bound on probabilistic degree.
A modulo-$p$ gate outputs one when the sum of its inputs is divisible
by $p$; for $p=2$ it is the complement of XOR.

\begin{lemma}[Probabilistic polynomials for $\mathsf{AC}^0{[}\mathrm{MOD}_p{]}$]
\label{lem:fp-circuit-approx}
Fix a prime $p$. Let $C$ be a Boolean circuit of size $S\ge1$ and depth
$d\ge1$ with unbounded-fanin AND, OR, and modulo-$p$ gates, and NOT gates.
For every $\eta\in(0,1)$ there is a distribution over polynomials in
$\F_p[X]$ of degree at most
\[
 \bigl((p-1)\lceil\log_p(S/\eta)\rceil\bigr)^d,
\]
each Boolean-valued on Boolean inputs, that agree with $C$ at every fixed
Boolean input with probability at least $1-\eta$.
\end{lemma}
\begin{proof}
A modulo-$p$ gate on $Y_1,\ldots,Y_a$ has the exact polynomial
$1-(\sum_iY_i)^{p-1}$ of degree $p-1$, and NOT is $1-Y$. For an OR gate
put $r=\lceil\log_p(S/\eta)\rceil$, choose independent uniform linear
forms $L_1,\ldots,L_r$ over $\F_p$ in its inputs, and use
\[
 1-\prod_{j=1}^r\bigl(1-L_j(Y)^{p-1}\bigr).
\]
This is exact at the zero input. At a nonzero Boolean input each $L_j(Y)$
is uniform on $\F_p$, so the polynomial wrongly outputs zero with
probability $p^{-r}\le\eta/S$. It has degree $(p-1)r$ and is Boolean-valued.
AND follows by complementing inputs and output. Choose the forms
independently at all gates and compose. At a fixed input, a union bound
shows that with probability at least $1-\eta$ every gate polynomial is
correct on the true values of its incoming wires; a topological induction
then gives agreement with $C$, also with shared subcircuits. The same
induction, with no correctness assumption, shows that the composition is
Boolean-valued.
\end{proof}
\begin{lemma}[Negligible change in the global event]
\label{lem:oracle-coin-comparison}
For each fixed $k$, for all sufficiently large $m$,
\begin{equation}
 \left|\mathbb P(E_{m,k})-\mathbb Q_m(E_{m,k})\right|<m^{-2}.
 \label{eq:oracle-comparison}
\end{equation}
\end{lemma}
\begin{proof}
Put
\[
 \delta_m=\sup_{n>T}\beta_n.
\]
Since $\gamma$ is negligible and $T=\lfloor\sqrt m\rfloor$,
$\delta_m=m^{-\omega(1)}$.
The tail supremum handles arbitrary, possibly nonmonotone $\gamma$.
It is positive because of the extra exponential term in \eqref{eq:oracle-bias}.

By Lemma~\ref{lem:oracle-event-depth} and Lemma~\ref{lem:fp-circuit-approx} with $p=2$, for every environment there is a probabilistic $\F_2$ polynomial of degree $m^{O_k(1)}$ approximating the event with pointwise error
$\eta=m^{-2}/10$.
Sampling the environment as additional polynomial randomness preserves the degree bound and the approximation guarantee after averaging.
Use one fixed finite coordinate set containing the parity bit of every potentially relevant mask row, namely all mask rows with query length at most $M$; coordinates unused by a particular environment are ignored.
The environment, the random approximation coefficients, and the substitution randomness below collectively select a polynomial on this common coordinate set.
Their law is the same in both experiments and is independent of the input coins.
No efficient sampling assumption on this auxiliary distribution is needed in Lemma~\ref{lem:coin-mixture}.

Reduce the unequal coordinate biases to common coins as follows.
For a variable corresponding to arity $n>T$, use a distinct independent input coin with probability $\beta_n/\delta_m$, and otherwise a fresh fair bit.
If the input coins have mean $1/2+\delta_m$, this produces a coin of mean $1/2+\beta_n$; if they are fair, all resulting bits are fair.
The choices are independent for distinct variables and are shared for repeated occurrences of the same variable.
Each fixed choice substitutes a variable or a constant, and hence does not increase polynomial degree.
The resulting probabilistic polynomial has acceptance probabilities within $\eta$ of
$\mathbb Q_m(E_{m,k})$ under fair input coins and of $\mathbb P(E_{m,k})$ under input coins of mean $1/2+\delta_m$.

Suppose the two event probabilities differed by at least $m^{-2}$.
The two acceptance probabilities would then differ by at least $(4/5)m^{-2}$.
Take $t=O(m^4)$ independent copies, with independent input coins and independent polynomial randomness, and threshold their sum at the midpoint of the two expectations.
Hoeffding's inequality makes both errors at most $0.1$, for a sufficiently large absolute constant in $t$.
Every Boolean function of $t$ bits has an exact multilinear $\F_2$ polynomial of degree at most $t$, so this threshold composition has degree
$t\,m^{O_k(1)}=m^{O_k(1)}$.
Lemma~\ref{lem:coin-mixture} with $p=2$ requires degree $\Omega(1/\delta_m)=m^{\omega(1)}$, a contradiction for all sufficiently large $m$.
This proves \eqref{eq:oracle-comparison}.
\end{proof}

\subsection{Completing the separation}

\begin{proof}[Proof of Theorem~\ref{thm:negligible-oracle}]
For each fixed $k$, \eqref{eq:oracle-reference-hard} and
Lemma~\ref{lem:oracle-coin-comparison} give
\[
 \mathbb P(E_{m,k})\le e^{-c m^{k+2}}+m^{-2}
\]
for all sufficiently large $m$.
The sum over $m$ is finite.
By the first Borel--Cantelli lemma, with $\mathbb P$-probability one, only finitely many $E_{m,k}$ occur.
Intersecting these probability-one events over the positive integers $k$ shows that almost surely, for every $k$ and all sufficiently large $m$, no oracle circuit of description length at most $m^k$ computes $L^A$ even on all the designated inputs.
In particular $L^A\notin\mathsf P^A/\mathsf{poly}$, whereas
$L^A\in\mathsf{UP}^A\subseteq\mathsf{NP}^A$ by \eqref{eq:oracle-language}.

This probability-one hardness event intersects the event $G$, whose probability exceeds $0.99$ by \eqref{eq:oracle-good-all}.
Any oracle in their intersection satisfies all three conclusions, with the uniform transformation \eqref{eq:oracle-pruner}.
\end{proof}

\subsection{The relativization barrier}

\begin{corollary}[Limit on relativizing threshold improvements]\label{cor:oracle-threshold}
For every fixed negligible $\gamma:\mathbb N_{\ge1}\to[0,1/16]$, the implication
\[
 \text{all-input odd pruning with success }1/2+\gamma(n)
 \quad\Longrightarrow\quad
 \mathsf{NP}\subseteq\mathsf P/\mathsf{poly}
\]
is false relative to some oracle.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:negligible-oracle}.
\end{proof}

Together with the explicit oracle-collapse Lemma~\ref{lem:collapse-relativizes}, this establishes the distinction between inverse-polynomial and negligible excess for fully relativizing polynomial-size collapse arguments.
Theorem~\ref{thm:irregular-dichotomy} below extends this distinction to all irregular excess functions. Ordinary improvements by nonrelativizing methods remain possible.
For positive $\gamma$, it is consistent with the upper bound
$(s+\gamma(n)^{-1})^{O(1)}$ of Corollary~\ref{cor:ladder}, which is superpolynomial for negligible $\gamma$.

The proof addresses the full oracle model, including direct oracle access, inspection of the pruning implementation, and applications to modified circuit descriptions.
The independent input variables in the comparison are the latent row-parity coins; the final oracle entries are not asserted to be independent under the biased distribution.

A different classical oracle construction of Beigel, Buhrman, and Fortnow \cite[Theorem~1.4]{BBF} has
$\mathsf P^A=\mathord\oplus\mathsf P^A$ and $\mathsf{NP}^A=\mathsf{EXP}^A$.
It does not give the present nonuniform separation: randomized isolation then implies
$\mathsf{NP}^A\subseteq\mathsf{BPP}^A\subseteq\mathsf P^A/\mathsf{poly}$.

\subsection{Arbitrary excess functions}

For an arbitrary function $\gamma:\mathbb N_{\ge1}\to[0,1/2]$, put
\[
 G_c=\{n\ge1:\gamma(n)\ge n^{-c}\}.
\]
Say that $\gamma$ has polynomially dense good lengths if there are positive
integers $c,K,v_0$ such that
\begin{equation}
 \forall v\ge v_0,\qquad [v,v^K]\cap G_c\ne\varnothing.
 \label{eq:irregular-density}
\end{equation}
Intervals here and below contain integers. No computability or monotonicity
assumption is made on $\gamma$.

\begin{theorem}[Dichotomy for arbitrary excess functions]\label{thm:irregular-dichotomy}
Exactly one of the following alternatives applies.
\begin{enumerate}
\item Condition \eqref{eq:irregular-density} holds. Relative to every oracle
      $A$, a polynomial-size randomized parity-pruning transformation with
      odd-success at least $1/2+\gamma(n)$ on every satisfiable circuit
      with $n\ge1$ variables implies
      $\mathsf{NP}^A\subseteq\mathsf P^A/\mathsf{poly}$.
\item Condition \eqref{eq:irregular-density} fails. There are an oracle $A$
      and a uniform randomized polynomial-time, same-variable pruning
      transformation with odd-success at least $1/2+\gamma(n)$ on every
      satisfiable oracle circuit with $n\ge1$ variables, while
      $\mathsf{UP}^A\not\subseteq\mathsf P^A/\mathsf{poly}$.
\end{enumerate}
Thus \eqref{eq:irregular-density} exactly characterizes which prescribed
excess functions force this collapse by an implication valid relative to
every oracle. This is not an unrelativized classification.
\end{theorem}

\begin{proof}[The collapse alternative]
For each sufficiently large description length $h$, choose nonuniformly
$N_h\in[h,h^K]\cap G_c$. Given a circuit $H$ on $v\le h$ variables, form
\[
 H^+(x,z)=H(x)\wedge[z=0^{N_h-v}].
\]
Its size is polynomial in $h$. Run the hypothesized pruning transformation
on $H^+$, then substitute zero for all added variables in the resulting
circuit. The resulting transformation preserves the original variables and
its retained solution set is in bijection with the retained solutions of
the padded circuit. Its odd-success is at least
\[
 \frac12+\gamma(N_h)\ge\frac12+N_h^{-c}
 \ge\frac12+h^{-Kc}.
\]
Only $O(\log h)$ bits of advice are needed to specify $N_h$.
Proposition~\ref{prop:length-gap} and Lemma~\ref{lem:collapse-relativizes}
therefore give the stated conclusion. Finitely many small input lengths
are irrelevant and can be handled by exhaustive search.

Alternatively, the arity-based collapse alone suffices: for description
length $h$, advise one good padded arity $N_v\in[v,v^K]$ for each
$v_0\le v\le h$. This uses $O(h\log h)$ advice bits and gives excess
$v^{-Kc}$ on every such arity. The finitely many smaller arities can be
solved exactly by enumeration.
\end{proof}

\begin{proof}[The separation alternative]
Negating \eqref{eq:irregular-density} shows that, for every positive
integers $c,K$ and every lower bound $u$, there is $v\ge u$ such that
\[
 \gamma(n)<n^{-c}\qquad\text{for every }n\in[v,v^K].
\]
Consequently choose strictly increasing integers $a_j$, for $j\ge2$, with
$a_j\ge2^{j^2}$ and
\begin{equation}
 \gamma(n)<n^{-j}\qquad(a_j\le n\le a_j^j).
 \label{eq:irregular-windows}
\end{equation}
In particular, $2^{-a_j}\le a_j^{-j}$. Put $m_j=a_j^2$.

Use the same hidden-witness base oracle and the same mask-row construction
as in Theorem~\ref{thm:negligible-oracle}. Keep
\[
 a(h)=4h+32,\qquad \ell(h)=16(h+1)^4,
\]
but replace the row parity excess by
\begin{equation}
 \beta_n=
 \begin{cases}
  2\gamma(n)+2^{-n-5},&\gamma(n)\le1/16,\\
  1/2,&\gamma(n)>1/16.
 \end{cases}
 \label{eq:irregular-row-bias}
\end{equation}
The second case means that the row parity bit is deterministically one.
It therefore meets the requested success guarantee on every seed,
including the endpoint $\gamma(n)=1/2$.
In the first case, the margin above the requested excess is at least
$2^{-n-5}$, so the previous Chernoff calculation gives failure probability
at most $\exp(-2^{2h+23})$ for each circuit description of length $h$.
The event that all circuit descriptions meet their guarantee consequently
still has probability greater than $0.99$.

Fix a circuit-description exponent $k$. At input length $m=m_j$, let
$M=m^k$, $T=a_j=\sqrt m$, and let $E_{m,k}$ be the event that some circuit
of description length at most $M$ correctly decides the hidden-witness
language on all $m^{k+2}$ designated inputs. Let $\mathbb Q_m$ make all
row parity bits of arity $n>T$ fair, leaving the primitive distribution of
all other data unchanged.

The reference-distribution argument did not require small-arity parity
bits to have small biases. It remains valid even when some of them are
deterministic. Conditional uniformity therefore again makes all large-arity
mask rows jointly independent uniform tables, independent of the base
blocks and the small-row primitive data. Exhaustive simulation of the
small-arity rows uses $2^{o(m)}$ base queries. The hidden-witness counting
bound and the union bound over circuit descriptions give
\begin{equation}
 \mathbb Q_m(E_{m,k})\le\exp(-\Omega(m^{k+2})).
 \label{eq:irregular-reference}
\end{equation}

It remains to compare the actual and reference distributions. Every mask
row accessible to a circuit with query length at most $M$ has source
description length, and hence arity, at most $M^{1/4}$. All its descendants
have still smaller query lengths. Thus only parity coordinates with
\begin{equation}
 T<n\le M^{1/4}=a_j^{k/2}
 \label{eq:irregular-relevant-range}
\end{equation}
can matter after conditioning on the base blocks, all raw tables, and all
small-arity parity bits. If this range is empty, the actual and reference
probabilities agree exactly.

For fixed $k$ and all sufficiently large $j$, the range
\eqref{eq:irregular-relevant-range} lies inside
$[a_j,a_j^j]$. Throughout it, \eqref{eq:irregular-windows} places
$\gamma(n)$ in the first case of \eqref{eq:irregular-row-bias} and gives
\[
 0<\beta_n\le2a_j^{-j}+2^{-a_j-5}
 <3a_j^{-j}=3m_j^{-j/2}.
\]
Take $\delta_{j,k}$ to be the maximum of $\beta_n$ on this finite relevant
range. Unlike a tail supremum, this maximum ignores high-bias arities that
the event cannot reach. For each fixed $k$,
\[
 \delta_{j,k}=m_j^{-\omega(1)}\qquad(j\to\infty).
\]

The existing constant-depth compilation applies unchanged: after fixing
the stated environment, all oracle bits shorter than $\ell(T+1)$ are
constant in the remaining parity coordinates. Fourth-root dependencies
therefore yield depth $O(1+\log(k+2))$ and size $\exp(m^{O_k(1)})$ for the
global event. Approximation by probabilistic $\mathbb F_2$ polynomials,
the randomized substitution to common coins, and the coin
degree lower bound imply
\begin{equation}
 \left|\mathbb P(E_{m_j,k})-\mathbb Q_{m_j}(E_{m_j,k})\right|
 <m_j^{-2}
 \label{eq:irregular-comparison}
\end{equation}
for every sufficiently large $j$, with $k$ fixed. More explicitly, a gap
at least $m_j^{-2}$ would give a probabilistic polynomial of degree
$m_j^{C_k}$ solving the coin problem of Lemma~\ref{lem:coin-mixture}
with $p=2$ and bias $\delta_{j,k}$; its required degree is
$\Omega(1/\delta_{j,k})=m_j^{\omega(1)}$.

Combining \eqref{eq:irregular-reference} and
\eqref{eq:irregular-comparison}, the sum of
$\mathbb P(E_{m_j,k})$ over $j$ is finite. By Borel--Cantelli, almost surely
only finitely many of these events occur, for each fixed $k$.
Intersect over all $k$. Almost surely the hidden-witness language, which
belongs to $\mathsf{UP}^A$, has no polynomial-size oracle circuit family:
each proposed polynomial bound fails at infinitely many lengths $m_j$.
Intersect this probability-one event with the event of probability greater than $0.99$
giving all-input parity pruning. The resulting oracle proves the second
alternative.
\end{proof}

\paragraph{Two irregular examples.}
Let $\gamma$ equal $1/2$ at the lengths $2^{2^j}$ and zero elsewhere.
Successive nonzero lengths are squares, so the first alternative applies.
In contrast, if $\gamma$ equals $1/2$ only at lengths $2^{j!}$, successive
lengths have unbounded power ratios. For every fixed $K$, intervals
$[v,v^K]$ avoiding these lengths occur arbitrarily far out, and the second
alternative applies. Hence even perfect odd pruning at infinitely many
arities is compatible with the oracle separation when those arities have
sufficiently large gaps.

\section{Open questions}\label{sec:questions}

Does every unbounded gain $np(n)\to\infty$ on affine inputs force
$\coNP\subseteq\NP/\poly$? Even for $(\log n)/n$ a proof would have to
use a property unavailable in the oracle of
Section~\ref{sec:oracle-window}. The finite transfer gives
nondeterministic circuits of size $2^{o(v)}$ for unsatisfiability at
every rate $\omega((\log n)/n)$ (Corollary~\ref{cor:neth}). Without a
cryptographic assumption we do not know whether rates between
$\omega(1/n)$ and $O((\log n)/n)$ are consistent with the hypothesis
stated after that corollary; under indistinguishability obfuscation and
a nonuniform exponential time hypothesis they are not~\cite{BDobf}.

Does any fixed inverse power $n^{-\delta}$, $0<\delta<1$, of unique
isolation force $\NP\subseteq\Pp$? The oracle of
Corollary~\ref{cor:heights} rules out an argument that works relative
to every oracle, even if the guarantee is extended to all satisfiable
inputs. For the relativized problem itself, a remaining task is to
characterize the deterministic implication beyond subpolynomial
reciprocals, especially for rates with long gaps between good arities.

For odd isolation, the ordinary gap between excess $2^{-n-2}$
(Proposition~\ref{prop:baseline}) and inverse-polynomial excess
remains open. Theorem~\ref{thm:parity-dichotomy} shows that a
relativizing argument cannot close it from above, and
Theorem~\ref{thm:nueth-parity} narrows it to the constant in the
exponent under a nonuniform exponential time hypothesis. Finally, does
odd isolation with negligible excess still give
$\coNP\subseteq\NP/\poly$? The oracle of
Section~\ref{sec:oracle-barrier} leaves this open.

\section*{Use of AI tools}
In Sections~\ref{sec:transfer}, \ref{sec:iterate},
\ref{sec:oracle-window} and~\ref{sec:detoracle}, OpenAI's ChatGPT
(Codex) assisted in developing the one-sided comparison, the iteration
criteria and the oracle constructions, and in drafting and checking the
arguments and exposition. Anthropic's Claude was used to review drafts,
including checking proofs and citations. It proposed
Corollaries~\ref{cor:neth} and~\ref{cor:cnf} and the $\UP\cap\coUP$
form of Theorem~\ref{thm:sparserows}, drafted the consolidated
coin-problem lemmas of Section~\ref{sec:oracle-barrier}, and drafted the
introduction and technical overview of this combined version.
The author takes full responsibility for all content.


\begin{thebibliography}{99}
\raggedright

\bibitem{BBF}
R.~Beigel, H.~Buhrman and L.~Fortnow.
NP might not be as easy as detecting unique solutions.
In \emph{Proceedings of the 30th ACM Symposium on Theory of Computing (STOC)}, 1998.

% Update the publication data in this entry once the proceedings appear.
\bibitem{BD}
S.~Ben Daniel.
Witness isolation with inverse-polylogarithmic success implies
$\NP\subseteq\Pp$: A self-improving minimax transfer.
Manuscript, 2026.

\bibitem{constant}
S.~Ben Daniel.
Constant-probability witness isolation implies $\NP\subseteq\Pp$.
\href{https://arxiv.org/abs/2609.29302}{arXiv:2609.29302}, 2026.

\bibitem{explicit}
S.~Ben Daniel.
Near-inverse-linear barriers for explicit affine witness isolation.
\href{https://arxiv.org/abs/2610.11432}{arXiv:2610.11432}, 2026.

\bibitem{BDobf}
S.~Ben Daniel.
Obfuscation and the inverse-linear barrier for witness isolation.
Manuscript, 2026.

\bibitem{BP2020NUETH}
H.~Bennett and C.~Peikert.
Hardness of bounded distance decoding on lattices in $\ell_p$ norms.
In \emph{35th Computational Complexity Conference (CCC)}, LIPIcs 169, pages 36:1--36:21, 2020.
\href{https://doi.org/10.4230/LIPIcs.CCC.2020.36}{doi:10.4230/LIPIcs.CCC.2020.36}.

\bibitem{CCHO}
J.-Y.~Cai, V.~T.~Chakaravarthy, L.~A.~Hemaspaandra and M.~Ogihara.
Competing provers yield improved Karp--Lipton collapse results.
\emph{Information and Computation} 198:1--23, 2005.
\href{https://doi.org/10.1016/j.ic.2005.01.002}{doi:10.1016/j.ic.2005.01.002}.

\bibitem{CGIMPS}
M.~L.~Carmosino, J.~Gao, R.~Impagliazzo, I.~Mihajlin, R.~Paturi and
S.~Schneider.
Nondeterministic extensions of the strong exponential time hypothesis
and consequences for non-reducibility.
In \emph{ITCS}, pp.~261--270, 2016.
\href{https://doi.org/10.1145/2840728.2840746}{doi:10.1145/2840728.2840746}.

\bibitem{DKMW}
H.~Dell, V.~Kabanets, D.~van Melkebeek and O.~Watanabe.
Is Valiant--Vazirani's isolation probability improvable?
\emph{Computational Complexity} 22:345--383, 2013.
\href{https://doi.org/10.1007/s00037-013-0059-7}{doi:10.1007/s00037-013-0059-7}.
Theorem numbering follows the \href{https://pages.cs.wisc.edu/~dieter/Papers/isolation-full.pdf}{authors' full version}.

\bibitem{FH06}
P.~Faliszewski and L.~A.~Hemaspaandra.
The consequences of eliminating NP solutions.
\href{https://arxiv.org/abs/cs/0606009}{arXiv:cs/0606009}, 2006.

\bibitem{FY}
D.~Fried and G.~E.~Yaron.
Algorithmic aspects of Toda's theorem.
\href{https://arxiv.org/abs/2509.13871}{arXiv:2509.13871}, 2025.

\bibitem{Gupta}
S.~Gupta.
Isolating an odd number of elements and applications in complexity theory.
\emph{Theory of Computing Systems} 31(1):27--40, 1998.
\href{https://doi.org/10.1007/s002240000075}{doi:10.1007/s002240000075}.

\bibitem{HOW02}
L.~A.~Hemaspaandra, M.~Ogihara and G.~Wechsung.
Reducing the number of solutions of NP functions.
\emph{Journal of Computer and System Sciences} 64(2):311--328, 2002.
\href{https://doi.org/10.1006/jcss.2001.1815}{doi:10.1006/jcss.2001.1815}.

\bibitem{LSSTV}
N.~Limaye, K.~Sreenivasaiah, S.~Srinivasan, U.~Tripathi and S.~Venkitesh.
A fixed-depth size-hierarchy theorem for $\mathsf{AC}^0[\oplus]$ via the coin problem.
In \emph{Proceedings of the 51st ACM Symposium on Theory of Computing (STOC)}, 2019.
Full version: ECCC TR18-157, \url{https://eccc.weizmann.ac.il/report/2018/157/}.

\bibitem{RST}
B.~Rossman, R.~A.~Servedio and L.-Y.~Tan.
An average-case depth hierarchy theorem for Boolean circuits.
In \emph{FOCS}, pp.~1030--1048, 2015.
\href{https://doi.org/10.1109/FOCS.2015.67}{doi:10.1109/FOCS.2015.67}.
Full version: \href{https://arxiv.org/abs/1504.03398}{arXiv:1504.03398}.

\bibitem{SrinivasanHegedus}
S.~Srinivasan.
A robust version of Heged\H{u}s's lemma, with applications.
\emph{TheoretiCS} 2, Article~5, 2023.
\href{https://doi.org/10.46298/theoretics.23.5}{doi:10.46298/theoretics.23.5}.

\bibitem{VV}
L.~G.~Valiant and V.~V.~Vazirani.
NP is as easy as detecting unique solutions.
\emph{Theoretical Computer Science} 47:85--93, 1986.
\href{https://doi.org/10.1016/0304-3975(86)90135-0}{doi:10.1016/0304-3975(86)90135-0}.

\end{thebibliography}
\end{document}